\newif\iflongversion
\ifdefined\FixedErrorOnly\longversionfalse\else\longversiontrue\fi
\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype,booktabs,array}

\usepackage[hidelinks,pdfusetitle]{hyperref}
\hypersetup{pdfauthor={Zhongpai Gao},
 pdfsubject={Quantum memory for conditional future generation}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\E}{\mathbb E}
\newcommand{\KL}{D_{\mathrm{KL}}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Gc}{G^{\mathrm{cl}}}
\newcommand{\Gq}{G^{\mathrm q}}
\newcommand{\Mc}{M_{\mathrm{cl}}}
\newcommand{\Mq}{M_{\mathrm q}}

\DeclareMathOperator{\rank}{rank}
\title{Classical and Quantum Memory for Conditional Future Generation}
\author{Zhongpai Gao\thanks{Correspondence: \href{mailto:gaozhongpai@gmail.com}{gaozhongpai@gmail.com}.}\\[2pt]
  \small United Imaging Intelligence, Boston, MA, USA}
\date{}
\begin{document}
\maketitle
\iflongversion\else
\begin{center}\small Fixed-error results from the full article, Sections 1--5\end{center}
\fi
\begin{abstract}
A recorder follows several independent signals. When the input
stops, it must generate a continuation of each signal using only
what it has kept in memory. How much can it save by using qubits?
For one binary model, 500 recordings require exactly 500 classical
bits or 250 qubits even at a total error of $10^{-24}$ nat over the
entire future. Ignoring the past costs more than $10^{-7}$ nat.
For two recordings with signal parameter $t$ tending to zero,
we find the least possible error to first order. It is $4t^{12}$ both
with four classical states and with one qubit.
More generally, for an open family of two-state hidden Markov
models, the minimum is $k$ bits or $\lceil k/2\rceil$ whole qubits
for any fixed positive error budget and all sufficiently large $k$.
The classical recorder may use private randomness. Both devices
reuse the same memory for reading and generation.
The lower bound rests on a simple fact. If a finite-dimensional
generator's average error per symbol tends to zero, changing its
initial state lets it generate the stationary signal exactly.
Continuing a particular recording still requires information from
its past. We show how to store that information within the same
budget for weakly dependent signals.
\end{abstract}

\section{Introduction}
Consider a light that switches between two colours. The colour
you see gives a weak clue about a hidden switch. The switch,
in turn, affects the next colour. If the device knows the model
and starts a fresh simulation, one bit suffices. It stores the
position of the switch and draws the next colour and switch
position together.

Now interrupt a recording of the light. The device has seen the
colours, but it has never seen the switch. Which position should
it start from? The answer is a probability that changes with
every observation. In our example, no finite string of colours
can erase all information from earlier observations. The device
has to keep updating its estimate for as long as the recording lasts.

We consider $k$ independent recordings and allow one memory for all
of them. At each step the device reads a tuple of $k$ symbols.
When reading ends, it uses that same memory to emit one tuple at
a time. We compare the law of the continuation with the true
conditional law using relative entropy. The device can toss private
coins. We average over these coins before we assess the distribution
it generates. All information kept between steps counts towards the
memory budget.

\paragraph{What one qubit buys.}
For a nonempty open set of strictly positive two-state models with
invertible symbol matrices, the answer for a large collection of
recordings is particularly simple. Fix any total error allowance
$\varepsilon>0$. For all sufficiently large $k$ the optimal costs
are
\[
 \boxed{\quad k\ \text{classical bits}
 \qquad\text{or}\qquad \lceil k/2\rceil\ \text{whole qubits}.\quad}
\]
The classical lower bound allows arbitrary randomized updates.
The quantum lower bound allows joint operations on all the signals.
The threshold for $k$ can depend on the source and on $\varepsilon$.
For a particular source the error achieved at these costs decreases
exponentially in $k$. Section~\ref{sec:example} gives explicit parameters.
For two recordings we can locate the error at which these memory
sizes cease to suffice. The first term that neither device can
track is a product of the three most recent signs. This gives a
matching lower bound even if we score just the next pair of symbols.

\paragraph{Why the costs can be determined exactly.}
There are two obstacles. First, a small error on every future block
might seem to allow a cheaper generator than exact simulation.
Section~\ref{sec:exact} rules this out for the stationary law. We
calculate the state the generator would have after emitting each
possible prefix, and average these states using the true probabilities. A limit of these averages gives an exact
starting state. This yields a lower bound that remains useful even
for signals very close to independent noise.

Second, it could take more memory to read the observations than
to generate the signal. In Section~\ref{sec:fixed} we build a
randomized recorder that is usually idle. An occasional label with a plus or minus
sign carries the small correction to the hidden-state
probabilities. A cap on the sum of the labels keeps the maximum
memory small. We control the effect of enforcing this cap at every
step, however long the recording. Once reading ends, two streams
with $n$ hidden states each can share an $n$-dimensional quantum
generator when the source is sufficiently close to uniform independent
noise. Both parts of the construction work throughout a neighbourhood,
and the memory lower bound holds wherever the observed process has
full rank.

\iflongversion
\paragraph{Other accuracy regimes.}
Fixed total error and increasing precision lead to different
questions. For one dependent two-state source with positive,
invertible symbol matrices, the optimal costs as $\varepsilon\downarrow0$
are $\log_2\log(1/\varepsilon)+O(1)$ bits and half as many qubits
to leading order. Section~\ref{sec:joint-statement} states a bound
covering both the number of streams and the accuracy.
Sections~\ref{sec:universal}--\ref{sec:joint-proof} give the proofs
for general positive sources and identify the cost of restricting
which streams may share memory. Readers interested only in the
fixed-error result can stop after Section~\ref{sec:example}.
\fi

\subsection{Relation to earlier work}\label{sec:related}
Feng and Meng~\cite[Sections 4.5 and 6.4]{FengMeng} distinguish answering questions about a
future from producing it one symbol at a time. A randomized generator
can start the true source from an approximate distribution on its
hidden states. Their question about randomization during observation
also motivates this work. The earlier version of this paper~\cite{GaoFirst}
studied the accuracy needed on one stream. Here a single budget covers
the whole array. A related study of time reversal~\cite{GaoReversal}
scores the forecast from the particular memory label that was retained.
For example, a recorder that chooses a fair random bit and then
outputs it generates a perfect fair coin. If we judge each stored
bit as a separate forecast for a fair coin, each forecast assigns
probability zero to one possible outcome and has infinite loss.

Quantum savings in exact simulation are well established
\cite{Garner2017,Ghafari2019,Elliott2020,Slim}.
Work on linear and quantum realizations gives lower bounds on
the size of a generator from the statistics of its output
\cite{MonrasWinter,FanizzaLumbrerasWinter,WolfPerezGarcia,Zonnios,Riechers}.
We use the familiar count of $D^2$ real coordinates for dimension
$D$. Theorem 2 of Riechers and Elliott~\cite{Riechers} gives the square-root lower bound for exact quantum models. The step needed here is to transfer exact bounds to devices
allowed cumulative error and then fit the \emph{observation} procedure
into that same space. Entropy costs for many copies
\cite{Palsson,Binder} address a related question. We bound the
largest dimension ever retained, including rare outcomes.
Recent work on limits of exact models~\cite{Echoes} studies how
the entropy of the memory can change as a source approaches a
simpler one. Here the dimension bound can be sensitive even to a
very small dependence, as the binary example will illustrate.

Blackwell and Dubins~\cite{Blackwell} prove agreement of conditional
predictions under absolute continuity. Bounded cumulative relative
entropy implies this continuity. Our argument uses only a vanishing
average along some sequence of horizons and the finite-dimensional form of the
generator. It also gives a finite-horizon lower bound.
Benoist, Greggio and Pellegrini~\cite[Theorem 3.1]{Sectors}
show that distinct sectors of a repeated quantum measurement have
positive relative entropy rate. Our block argument takes an arbitrary
stationary target and asks whether the given generation rule can
produce it from some initial state.
Work on approximation uses divergence per symbol~\cite{Yang2023} or
other accuracy measures~\cite{Banchi,SundarHMM}. Related tasks include
responding to an external input~\cite{Thompson2017} and estimating
the probabilities of selected future events~\cite{ChenInference}.
Here a device first observes an external signal and then supplies
the entire continuation itself.

\section{Source, memory and loss}\label{sec:model}

Unsubscripted logarithms are natural. A classical memory has $D$ states and a
quantum memory is a register of dimension $D$. We use
$\diamond\in\{\mathrm{cl},\mathrm q\}$ to select the memory type
and write
\begin{equation}\label{eq:linear-memory-size}
 r_D=\begin{cases}D&\diamond=\mathrm{cl},\\D^2&\diamond=\mathrm q.
       \end{cases}
\end{equation}
These are the dimensions of the real linear spaces containing a
probability row or a Hermitian matrix. Normalization leaves $D-1$ or
$D^2-1$ free coordinates, but linear forecast matrices can have rank
$D$ or $D^2$. We use $r_D$ for that rank bound.

\subsection{The source}

A hidden Markov source has $n$ hidden states and a finite alphabet
$\mathcal A$. It is specified by $n\times n$ matrices $T_a=T^a$, one
for each symbol, whose entries are positive and whose sum is
row-stochastic. The entry $T_a(i,j)$ is the probability of emitting
$a$ and moving from hidden state $i$ to $j$. The matrices are known to
the device. Their sum has a unique stationary row $\pi$, and we use the
stationary source: if $Z_t$ is the hidden state after the symbol $X_t$,
then $Z_t\sim\pi$ and
\[
 \Pr(X_{t+1}=a,Z_{t+1}=j\mid X_{\le t},Z_{\le t})=T_a(Z_t,j).
\]
For an observed past $H$, let $p_H$ be the conditional distribution of
the current hidden state, written as a row. We call it the
\emph{posterior}. For any row $p$ of hidden-state probabilities, write
$P_p$ for the law of the future when the hidden state starts with
distribution $p$. Then
\begin{equation}\label{eq:affine-simplex}
 P_p=\sum_{i=1}^np_iP_{e_i},\qquad
 \mathcal F_a(p)=\frac{pT_a}{pT_a\mathbf1},
\end{equation}
where $e_i$ is the $i$th point mass and $\mathcal F_a$ is the update
of the posterior when $a$ is observed. For a word $w=a_1\cdots a_k$
put $T_w=T_{a_1}\cdots T_{a_k}$ and
$\mathcal F_w(p)=pT_w/(pT_w\mathbf1)$. Then
\begin{equation}\label{eq:source-word-conditioning}
 \Pr(X_{t+1:t+|w|}=w\mid X_{\le t})=p_{X_{\le t}}T_w\mathbf1,
 \qquad p_{Hw}=\mathcal F_w(p_H).
\end{equation}
These identities hold first for finite histories; martingale
convergence gives them for the full past. If
$\varpi=\min_{a,i}(T_a\mathbf1)_i$, every conditional word probability
is at least $\varpi^{|w|}>0$.

The conditional law of the future given the past $H$ is $P_{p_H}$. It
depends on $H$ only through the posterior, but the posterior usually
takes infinitely many values.

\subsection{The device and its error}

The device reads the symbols of the source one at a time. When it
reads $a$, a classical device replaces its current state $s$ by a
random state drawn from row $s$ of a fixed stochastic matrix $K_a$. A
quantum device applies a fixed trace-preserving completely positive
(CPTP) map $\Phi_a$ to its density matrix on $\mathbb C^D$. The symbol
comes from the source; it is not obtained by measuring the memory. A
quantum update must be a valid channel on every input.

At a chosen time, the \emph{cut}, reading stops and the device must
produce the future itself. It may first apply one fixed channel to its
memory. It then emits symbols through nonnegative matrices, one for
each symbol, whose sum is stochastic, or through completely positive
maps whose sum is trace preserving. Reading and generating use the
same memory, and everything the device keeps from one step to the
next counts in $D$.

Let $Q_H$ be the law of the generated future given the observed past
$H$, after averaging over the device's own randomness. The error is
\begin{equation}\label{eq:risk}
 \mathcal R=\E_H\KL(P_{p_H}\Vert Q_H),\qquad
 \KL(P\Vert Q)=\sup_{k\ge1}\KL(P_{1:k}\Vert Q_{1:k}),
\end{equation}
where $P_{1:k}$ is the law of the first $k$ symbols and
$\KL(P_{1:k}\Vert Q_{1:k})=\sum_wP(w)\log(P(w)/Q(w))$. This is the
divergence between the laws of the entire future. At a finite horizon
the chain rule expresses it as the expected cumulative excess log
loss for the successive symbols. We call $\mathcal R$ the \emph{risk}.

The averaging matters. By convexity, if $S$ is the memory state,
\[
 \E_H\KL\bigl(P_{p_H}\Vert\E[Q_S\mid H]\bigr)
 \le\E_{H,S}\KL(P_{p_H}\Vert Q_S).
\]
The right-hand side scores each memory state separately and can need
much more memory. We use the left-hand side: the device is judged by
the distribution of what it generates after each past.

\paragraph{Admitted devices.}
The device is stationary and causal. For a classical device this
means a jointly stationary law of $(X_t,S_t)_{t\in\mathbb Z}$ with the
source as its first marginal, such that
\begin{align}
 \Pr(S_t=s'\mid X_{\le t},S_{<t})
   &=K_{X_t}(S_{t-1},s'),\label{eq:causal-kernel}\\
 S_{\le t}&\perp X_{>t}\mid X_{\le t}.\label{eq:nonanticipating}
\end{align}
The second condition says that the memory carries no information
about future symbols beyond what the observed past carries. No other
condition is imposed in the lower bounds. For a quantum device, let
$\mathcal H=\mathcal A^{\mathbb Z_{\le0}}$ be the space of observed
pasts. One measurable function $\rho$ on $\mathcal H$ assigns a
density matrix to each past, the register at time $t$ is in the state
$\rho(X_{\le t})$, and $\rho(Ha)=\Phi_a(\rho(H))$ for almost every $H$
and every symbol $a$. The generated law is linear in this density
matrix, as the classical generated law is linear in the conditional
distribution $\xi_H$ of the memory state.

The device may use fresh independent randomness and temporary
workspace at each step. Anything it retains, such as a record of
earlier outcomes, a random seed or a system entangled with the
register, is part of the memory and counts in $D$. In particular a
random choice between different update rules is not free: the device
would have to remember which rule it chose. The fixed description of
the update rules is not counted. The maps may have arbitrary real
coefficients; we do not study finite precision or total hardware cost.

For a source $S$, let $\Gc_D(S)$ and $\Gq_D(S)$ be the infima of the
risk over classical and quantum devices of size $D$, and write
$G_D^\diamond(S)$ for either. Let $\Mc(\varepsilon;S)$ and
$\Mq(\varepsilon;S)$ be the least sizes of devices with risk at most
$\varepsilon$.

\begin{lemma}\label{lem:causal-update}
The conditional distribution of the classical memory state,
$\xi_H=\Pr(S_t\in\cdot\mid X_{\le t}=H)$, satisfies
$\xi_{Ha}=\xi_HK_a$. For a word $w=a_1\cdots a_k$ write
$K_w=K_{a_1}\cdots K_{a_k}$ and
$\Phi_w=\Phi_{a_k}\circ\cdots\circ\Phi_{a_1}$. Then
$\xi_{Hw}=\xi_HK_w$ and $\rho(Hw)=\Phi_w(\rho(H))$ for every word,
on one set of pasts of full measure.
\end{lemma}
\begin{proof}
Condition~\eqref{eq:nonanticipating} at time $t-1$ gives
$\Pr(S_{t-1}=s\mid X_{\le t})=\Pr(S_{t-1}=s\mid X_{\le t-1})$.
Conditioning \eqref{eq:causal-kernel} on $X_{\le t}$ therefore gives
$\xi_{Ha}(s')=\sum_s\xi_H(s)K_a(s,s')$ on $\{X_t=a\}$. The quantum
identity is part of the model. Iteration gives the word identities.
There are countably many words and each has positive conditional
probability, so one set of full measure serves all of them.
\end{proof}

\subsection{From hidden-state error to entire-future error}

A device that starts the exact source from a slightly wrong
hidden-state distribution makes a small error on the entire future.

\begin{lemma}\label{lem:hidden-kl}
For any $n$-state source and probability rows $p,q$ with $q_i>0$,
\begin{equation}\label{eq:hidden-kl-simplex}
 \KL(P_p\Vert P_q)\le\KL(p\Vert q)
       \le\sum_i\frac{(p_i-q_i)^2}{q_i}.
\end{equation}
\end{lemma}
\begin{proof}
At every finite horizon the future is obtained from the initial
hidden state by a fixed random map. Such a map cannot increase the
divergence, and the divergence is at most the chi-square distance;
taking the supremum over horizons proves
\eqref{eq:hidden-kl-simplex}.
\end{proof}
\subsection{Several independent streams}\label{sec:joint-statement}

At every step the device now receives a tuple of symbols, one from
each of $k$ independent stationary copies of $S$. At the cut it must
generate their joint continuation, one tuple at a time. Only the
\emph{source} is required to factor. The device may process all
coordinates jointly. The tolerance $\varepsilon$ bounds one total
risk~\eqref{eq:risk} for the array.

Write $B_\diamond(k,\varepsilon)$ for the base-two logarithm of
the least admissible $D$ at total risk at most $\varepsilon$, so rounding up gives whole bits or qubits.
Let $a_{\rm cl}=1$, $a_{\rm q}=2$, so $r_D=D^{a_\diamond}$.
Put $I_S=I(X_{\le0};X_{>0})$ in nats.

\begin{proposition}[Information retained at the cut]\label{prop:cut-info}
For every $k$ and $\varepsilon>0$,
\[
 B_\diamond(k,\varepsilon)\ge (k I_S-\varepsilon)/\log 2 .
\]
\end{proposition}
\begin{proof}
For any finite future block, a device of dimension $D$ has
$Q_H(v)=\tr(\rho(H)E_v)$ with $E_v\ge0$ and $\sum_v E_v=I$.
Classical states and readouts give the diagonal case. In particular
$Q_H(v)\le D R(v)$ for the probability law $R(v)=\tr(E_v)/D$.
Writing $V$ for the true joint block and $H$ for the joint past gives
\[
 \varepsilon\ge \E_H\KL(P_{V\mid H}\Vert Q_H)
 \ge I(H;V)+\KL(P_V\Vert R)-\log D .
\]
Independence makes the first term $k$ times the one-stream block
information. Increase the block length to conclude.
\end{proof}

Let $\rho_S$ denote the rank of a table of word probabilities. Its rows
are indexed by a first word $u$ and its columns by a second word $v$.
The entry is the probability of seeing $u$ followed by $v$. In symbols,
the table is $[\pi T_u T_v\mathbf1]_{u,v}$ over all finite words,
including the empty word. It factors through the $n$ possible hidden states between the
two words, so its rank is at most $n$.

\iflongversion
\begin{theorem}[Shared storage]\label{thm:shared}
Put $m=\rho_S-1$ and $L_\varepsilon=\log(1/\varepsilon)$. For
any strictly positive source there is a constant $C_S$ such that for
every $k\ge1$ and $0<\varepsilon\le1$,
\begin{equation}\label{eq:shared}
 B_\diamond(k,\varepsilon)
 \le \frac{km}{a_\diamond}
            \log_2\!\left(1+\frac{L_\varepsilon}{k}\right)+C_S k .
\end{equation}
The reverse inequality with $-C_S k$ in place of $+C_S k$ holds for
positive invertible sources with either two hidden states or both
sets in~\eqref{eq:posterior-sets} having nonempty interior in their respective simplices.
The constant can depend on $S$ but is independent of $k$ and
$\varepsilon$.
\end{theorem}

For $I_S>0$ and fixed tolerance, Proposition~\ref{prop:cut-info} and
Theorem~\ref{thm:shared} give order $k$ bits or qubits. When
$L_\varepsilon/k$ grows without bound and the two-sided estimate
applies with $m>0$, the leading number of qubits is half the leading
number of classical bits. At fixed tolerance the theorem does not
identify their ratio. Section~\ref{sec:joint-proof} proves the result
after developing the one-stream estimates.

\fi
\section{From small cumulative error to exact generation}\label{sec:exact}

This section only requires stationarity and a finite output alphabet.
Let $P$ be the stationary law of the future, averaged over pasts, and
let $P_m$ denote its first $m$ symbols. Write $\mathcal K$ for the
simplex of device states or the set of density matrices. The generation
rule is fixed. For $r\in\mathcal K$ write $Q_{r,m}$ for its $m$-symbol
output law, which depends linearly on $r$. Let $G$ be the state
update when the output is ignored. It is the sum of the individual
output maps. In particular $G$ is continuous and maps $\mathcal K$
to itself.

\begin{theorem}[Exact generation from a new starting state]\label{thm:exact}
Suppose for some $r_0\in\mathcal K$ that
\[
  D_N=\KL(P_N\Vert Q_{r_0,N}),\qquad
  \liminf_{N\to\infty}D_N/N=0 .
\]
There is a state $r_*$ with $G r_*=r_*$ and $Q_{r_*,m}=P_m$ for
every $m$. More quantitatively, put
$\delta_m=\min_{r\in\mathcal K}\|P_m-Q_{r,m}\|_1$. Then
\begin{equation}\label{eq:finite}
 D_N\ \ge\ \tfrac12 \lfloor N/m\rfloor\,\delta_m^2
 \qquad(N,m\ge1).
\end{equation}
The same conclusions hold with $D_N$ replaced in the hypothesis
and bound by the expected conditional divergence of any recorder
using this generator.
\end{theorem}

\begin{proof}
Average the recorder's state just after its cut operation over the
true past to get $r_0$. Joint convexity gives
$D_N\le\E_H\KL(P_{1:N\mid H}\Vert Q_{H,1:N})$. Thus it suffices
to consider $D_N$. The bound is automatic if $D_N$ is infinite.

After a prefix $u$ of length $t$ let $r(u)$ be the generator's
conditional state. Apply the output maps in order to $r_0$ and
divide by the generator probability of $u$. This is well defined
on every true prefix up to time $N$ when $D_N<\infty$. Define
\[
  \bar r_t=\sum_{|u|=t} P_t(u)\, r(u).
\]
The weights here are the \emph{true} prefix probabilities.
For $t+m\le N$, the chain rule, followed by joint convexity, gives
\begin{align*}
 D_{t+m}-D_t
 &=\sum_{|u|=t}P_t(u)\,
  \KL\big(P(X_{t+1:t+m}\in\cdot\mid u)\Vert Q_{r(u),m}\big)\\
 &\ge \KL(P_m\Vert Q_{\bar r_t,m})\ge\tfrac12\delta_m^2 .
\end{align*}
Stationarity gives the first marginal in the second line and
Pinsker's inequality gives the last bound. Summing at
$t=0,m,2m,\ldots$ with $D_0=0$ proves~\eqref{eq:finite}.

A zero lower limit forces $\delta_m=0$ for every fixed $m$.
The sets $\{r:Q_{r,m}=P_m\}$ are nonempty by compactness.
They are closed and nested by marginalization, so one state $r$
works for all lengths. Stationarity implies that every $G^j r$
also works. Take a limit point of their Ces\`aro averages.
Linearity preserves every output law, and the difference between
an average and its image under $G$ tends to zero.
\end{proof}

Two distinctions are worth making. The initial state may change.
For a fair coin a generator can first emit a biased coin with both
probabilities positive and then switch to fair coins forever.
Its total divergence is finite but its first output is wrong.
Also, the new state need only reproduce the stationary law.
It need not use any information from the particular recording.

\begin{corollary}[The cost of any finite error]\label{cor:finite}
If $I_S<\infty$, the least size permitting \emph{some} finite total
error equals the least size of an exact stationary generator, for
either memory type. In particular these sizes agree at any tolerance
at least $I_S$. For $k$ independent copies and every finite tolerance,
\begin{equation}\label{eq:rankcost}
 B_{\rm cl}(k,\varepsilon)\ge k\log_2\rho_S,\qquad
 B_{\rm q}(k,\varepsilon)\ge \tfrac{k}{2}\log_2\rho_S .
\end{equation}
The rank bounds require no information assumption. For a general stationary source, $\rho_S$ denotes the rank of $[P(uv)]_{u,v}$, possibly infinite.
\end{corollary}
\begin{proof}
Theorem~\ref{thm:exact} proves necessity. Conversely, ignore all
observations and start the exact stationary generator at the cut.
Its error is $\sup_m I(H;X_{1:m})=I_S$. For a finite hidden
Markov source this is at most $\log n$ by conditioning on the
hidden state.

For an exact generator, $P(uv)$ pairs the unnormalized state after
$u$ with the linear functional giving the probability of $v$.
Thus the rank is at most $r_D$. A finite full-rank minor can be
taken with common prefix and suffix lengths. Indeed, pad shorter
prefixes on the left and sum over the added symbols by stationarity.
Pad shorter suffixes on the right and sum by marginalization. These
operations recover the original minor by row and column sums.
For $k$ independent copies the resulting fixed-length table is a
tensor power, so its rank is at least $\rho_S^k$. This argument
also works with arbitrarily large minors if the rank is infinite.
\end{proof}

There is a quantitative version. If $H$ is the full table of
prefixes of length $l$ and suffixes of length $m-l$, let $\sigma_j$
be its $j$th singular value, extended by zeros. Every generated
table has rank at most $r_D$. Its entrywise $\ell^1$ distance from
$H$ dominates its Frobenius distance, hence is at least
$\sigma_{r_D+1}$. Substitution into~\eqref{eq:finite} gives a
linear lower bound on cumulative loss whenever this value is
positive. A small singular value can make the bound hard to see
over short recordings.

\section{When observation fits inside the generator}\label{sec:fixed}

Fix $n\ge2$. Use $n$ symbols and $n$ hidden states. Write
$u=(1/n,\ldots,1/n)$ and $J=\mathbf1u$. At the reference source
$T_a=J/n$ for every symbol. Both the next symbol and the next
hidden state are then uniform and independent of everything else.
Neighbourhoods below are relative to $\sum_a T_a\mathbf1=\mathbf1$.

\begin{theorem}[Fixed total error]\label{thm:fixed}
There is a neighbourhood of this reference source, and constants
$C<\infty$ and $0<\beta<1$, with the following property.
Whenever $\rho_S=n$ in this neighbourhood and
$\varepsilon\ge Ck\beta^k$, the optimal costs satisfy
\begin{align}
 B_{\rm cl}(k,\varepsilon)&=k\log_2 n,\label{eq:clsharp}\\
 \tfrac{k}{2}\log_2 n\ \le\ B_{\rm q}(k,\varepsilon)
 &\le \lceil k/2\rceil\log_2 n .\label{eq:qsharp}
\end{align}
If $n$ is a square the lower bound is attained also for odd $k$.
Each neighbourhood contains an open set of full-rank sources with
positive invertible symbol matrices. For $n=2$ the minimum number
of whole qubits is $\lceil k/2\rceil$.
\end{theorem}

We first construct the generator. Then we show how to read the
observations with fewer than $n^{k/2}$ classical labels. These
labels can be stored in orthogonal quantum states. A fixed operation
at the cut converts the labels into the initial state of the generator.
This order of operations makes the larger of the two dimensions
sufficient.

\subsection{Generating two streams together}

We describe how to encode probabilities in a quantum state. We use a change of coordinates for a classical generator
with $d^2$ hidden labels. Choose $d^2$ linearly independent density
matrices $R_i$ on $\mathbb C^d$ with average $I/d$. For example,
add small traceless perturbations to $I/d$, using a real basis of
the traceless Hermitian matrices and the negative sum of the basis
as the last perturbation. The perturbations are affinely independent,
and taking traces turns any linear dependence of the states into an
affine one. Write $F_i$ for the trace-dual Hermitian basis, so
$\tr(F_i R_j)=\delta_{ij}$ and $\sum_i F_i=I$.

For each output $b$ with classical matrix $A_b$, define the linear map
\begin{equation}\label{eq:generation}
 \mathcal G_b(X)=\sum_{i,j}\tr(F_i X)\,A_b(i,j)R_j .
\end{equation}
On $\sum p_i R_i$ it produces the encoding of $pA_b$ without
normalization. Iteration therefore gives exactly the desired word
probabilities. Summed over outputs the maps preserve trace because
$\sum_b A_b$ is stochastic.

The dual matrices may have negative eigenvalues, so the formula
requires a positivity check. At a uniform reset with output
probability $c_b>0$, every entry of $A_b$ is $c_b/d^2$.
The map then sends $X$ to $c_b\tr(X)I/d$. Its Choi matrix is
$c_b I\otimes I/d$, positive definite. Since the Choi matrix
$\sum_{ij}A_b(i,j)F_i^{\mathsf T}\otimes R_j$ varies continuously,
all maps remain completely positive on a neighbourhood of the
reset~\cite{Choi}. There are only finitely many outputs. Thus the
maps form a valid quantum instrument, including on inputs that are
not encodings of classical distributions.

Apply this construction with $d=n$, $b=(a,a')$ and
$A_b=T_a\otimes T_{a'}$. Pair the streams and use an ordinary
$n$-state register for any leftover stream. For square $n$ one
can instead apply the construction to each stream with $d=\sqrt n$,
shrinking the neighbourhood if necessary. This proves the generation
cost in~\eqref{eq:qsharp} for every initial classical distribution,
including a correlated distribution on the $k$ hidden labels.

\subsection{Reading a weak signal with occasional labels}

Let $m=n-1$, $r=1/(2n)$ and write a hidden distribution as
\[
 p(x)=u+r\sum_{j=1}^m x_j(e_j-e_n).
\]
Here $e_j$ denotes a unit row. We use only $n-1$ coordinates
because the last probability follows from the others. The update $p\mapsto pT_a/(pT_a\mathbf1)$
in these coordinates is $x\mapsto f_a(x)$. For a power series let
$\|g\|_1^{\rm coef}$ denote the sum of absolute coefficients.
For any $s>0$, on a sufficiently small neighbourhood we have
\begin{equation}\label{eq:smallfilter}
 \max_{a,j}\|f_{a,j}\|_1^{\rm coef}<s,\qquad
 |x_j|\le1\ \text{for every posterior after one observation}.
\end{equation}
Indeed, the numerator for coordinate $j$ is
$[p(x)T_a(e_j^{\mathsf T}-\mathbf1/n)]/r$, an affine polynomial
whose coefficients vanish at the reference source. The affine
denominator tends in coefficient norm to $1/n$. Its reciprocal has
bounded coefficient norm by the geometric series. The second claim
follows from uniform continuity on the whole hidden simplex, including
starting distributions outside the coordinate cube.

For two hidden states there is just one coordinate, say $x$.
The chance of seeing a positive label of degree $j$ minus the chance
of seeing its negative partner will equal $x^j$. Thus one random
label can carry information about many powers across repeated runs.
For larger models we use products of powers of the coordinates.

Here is why powers help. A
probability distribution on memory labels updates linearly, whereas
$f_a$ involves division. The powers make the update linear on a
larger list. We first use a countable list solely for comparison.
For every nonzero multi-index $\alpha\in\mathbb N_0^m$, put
$|\alpha|=\sum_j\alpha_j$ and write
\[
 f_a(x)^\alpha=c_{\alpha0}+\sum_{\nu\ne0}c_{\alpha\nu}x^\nu,
 \qquad \sum_{\nu\ge0}|c_{\alpha\nu}|\le s^{|\alpha|}.
\]
The coefficients depend on $a$. The inequality follows by multiplying
absolutely convergent series.

The reference recorder is idle, denoted by $0$, or stores
$(\nu,\sigma)$ with sign $\sigma\in\{-1,1\}$. Choose $s$ small
and set
\[
 w_\alpha=s^{|\alpha|},\qquad
 w_0=1-\sum_{\alpha\ne0}w_\alpha=2-(1-s)^{-m}>0 .
\]
On reading $a$ choose a fresh index with these probabilities,
independently of the old label. Index zero makes the recorder idle.
At nonzero index $\alpha$, draw the new sign with mean
\begin{equation}\label{eq:bias}
 \frac{c_{\alpha0}+\sigma c_{\alpha\nu}}{w_\alpha}
 \quad\text{from }(\nu,\sigma),\qquad
 \frac{c_{\alpha0}}{w_\alpha}\quad\text{from idle}.
\end{equation}
The absolute coefficient bound makes these legitimate sign means. For a desired mean $h$, choose $+1$ with probability
$(1+h)/2$ and $-1$ otherwise.

For a true posterior $p(x)$ give the two signs at $\nu$ probabilities
$(w_\nu\pm x^\nu)/2$. These are nonnegative since~\eqref{eq:smallfilter}
applied to the preceding posterior gives $|x_j|\le s$.
The difference of the output sign probabilities at $\alpha$ is
$c_{\alpha0}+\sum_{\nu\ne0}c_{\alpha\nu}x^\nu=f_a(x)^\alpha$.
Thus these distributions follow the observations exactly, from one
time to the next. They are stationary functions of the past.

At the cut, label $(e_j,\sigma)$ selects the hidden distribution
$u+r\sigma(e_j-e_n)$, where the index $e_j$ here is a degree-one
multi-index. All other labels select $u$. Every entry is between
$1/(2n)$ and $3/(2n)$. Averaging over the labels gives exactly
$p(x)$. Only the degree-one labels enter this last operation.
Higher degrees are needed to update them.

\subsection{A fixed upper limit on the number of labels}

Give an idle label cost zero and a signed index cost $|\alpha|$.
For $k$ streams keep only tuples of total cost at most $bk$, with
$b>0$ chosen below. At each step draw the new index tuple from
the product distribution conditioned on the cap and apply
\eqref{eq:bias} independently given the old labels and new indices.
This defines a finite stochastic matrix for each incoming tuple.

For $0<z<1$ the number of permitted labels, including signs, is at most
\begin{equation}\label{eq:labelbound}
 \left[z^{-b}\{1+2((1-z)^{-m}-1)\}\right]^k .
\end{equation}
Indeed each permitted tuple contributes at least $z^{bk}$ to the
generating function. For instance, set $A=n^{1/4}$ and take
$z=1-(2/(1+A))^{1/m}$ and $b=\log n/(8\log(1/z))$.
The bracket is then $n^{3/8}<\sqrt n$.

For $1<y<1/s$ the probability $\delta$ that a reference draw exceeds
the cap is bounded by
\begin{equation}\label{eq:discard}
 \delta\le \left[y^{-b}\{w_0+(1-sy)^{-m}-1\}\right]^k .
\end{equation}
This is Markov's inequality applied to $y$ raised to the total cost.
Fix $y>1$ and then choose $s$ sufficiently small that
\[
 \beta=y^{-b}\{w_0+(1-sy)^{-m}-1\}/w_0<1 .
\]
For example take $y=2$ and $0<s<\tfrac12[1-(1+(2^b-1)/2)^{-1/m}]$,
decreasing $s$ until $w_0\ge1/2$. Then
$(1-2s)^{-m}-1<(2^b-1)w_0$, as required.
Only now do we choose the neighbourhood
in~\eqref{eq:smallfilter}.

\paragraph{Why errors cannot build up indefinitely.}
Both updates send every old tuple to the all-idle tuple with
probability at least $w_0^k$. Removing this common mass shows
that each contracts total variation by at most $1-w_0^k$.
For every past, starting the finite recorder further and further
back therefore gives a unique limiting distribution, independently
of the starting label. The limit is measurable and updates by the
prescribed rule. Equivalently, use independent random draws at each
time and start from the last all-idle draw. Such a draw exists almost
surely and depends only on the fresh randomness. This realizes a
stationary causal recorder.

On the same permitted input the two updates differ in total
variation by at most $\delta$, the cost of conditioning the index
draw. Compare the finite recorder to the product reference
distribution for the true pasts. Across one step their distance
$e$ becomes at most $(1-w_0^k)e+\delta$, by using the reference
kernel on both distributions before comparing kernels. Iterating
from the remote past bounds the distance by $\delta/w_0^k\le\beta^k$.
This estimate is uniform in the observations on the set where
the posterior recursion holds.

\paragraph{From label error to the entire future.}
Use the cut operation above on each coordinate. Let $P'$ and $Q'$
be the resulting true and approximate joint hidden distributions.
Their total variation distance is at most $\beta^k$. Both assign
each hidden tuple a mass between $(1/(2n))^k$ and $(3/(2n))^k$.
Consequently
\begin{align*}
 \KL(P'\Vert Q')&\le\KL(P'\Vert Q')+\KL(Q'\Vert P')\\
 &=\sum_h(P'(h)-Q'(h))\log\frac{P'(h)}{Q'(h)}
 \le 2k(\log 3)\,\beta^k.
\end{align*}
Starting either exact generator from these distributions cannot
increase divergence at any horizon. In the quantum device the cut
measures the stored label and prepares the corresponding mixture
of encoded hidden states. Unused dimensions can always be assigned
a fixed valid output. No label survives this operation.

\begin{proof}[Completion of the proof of Theorem~\ref{thm:fixed}]
Intersect the neighbourhoods for reading and generation. The
construction gives the asserted upper bounds with $C=2\log 3$.
Corollary~\ref{cor:finite} gives the lower bounds. To see that the
full-rank and invertibility conditions can hold together, let
$v_a=e_a-u$ and take
\[
 T_a=\tfrac1n[J+t(I-J)+t\mathbf1v_a+t v_a^{\mathsf T}\mathbf1^{\mathsf T}],
 \qquad 0<t\ll1 .
\]
The sum is $J+t(I-J)$ with stationary row $u$. On the splitting
into constants and their orthogonal complement, the lower block of
$nT_a$ is $tI$ and its scalar Schur complement is
$1-tn\|v_a\|^2=1-t(n-1)$. The entries are positive for small $t$.
The rows $uT_a=(u+t v_a)/n$ are independent, as are the columns
$T_a\mathbf1=(\mathbf1+nt v_a^{\mathsf T})/n$. The table of
two consecutive symbols therefore has rank $n$. No word erases all
dependence on earlier observations. Distinct hidden posteriors have
distinct one-step forecasts by column independence, and normalization
after an invertible word preserves distinctness. The full rank
guarantees a nonconstant posterior, while positivity preserves its
support upon conditioning on a finite continuation. All these strict
conditions persist on an open set.
\end{proof}

\section{Two examples with explicit costs}\label{sec:example}

\subsection{A binary signal that never resets}
Index the hidden states $i,j$ and the output $a$ by $-1,+1$, and put
\begin{equation}\label{eq:binary}
 T_a(i,j)=\tfrac14[1+tij+ta(i+j)],\qquad t=1/200 .
\end{equation}
All entries are positive, the stationary hidden distribution is
uniform, and $\det T_a=t(1-t)/4$. Consecutive outputs $a,b$
have probability $(1+ab t^2)/4$, so the output is dependent and
has rank two. The two singular values of the consecutive-output table are $1/2$
and $t^2/2$. Ignoring the past and emitting independent fair coins
therefore costs at least $\lfloor N/2\rfloor t^4/8$ nats over $N$
symbols by~\eqref{eq:finite}. At $t=1/200$ the coefficient of
$\lfloor N/2\rfloor$ is less than $10^{-10}$. The difference is
small on short recordings, but a fixed total budget has to cover
arbitrarily long ones.

No finite word makes the forecast independent of
the preceding past. Indeed the normalized action of any invertible
word matrix is injective on probability rows. The posterior varies with the past because of the dependence,
and the next-symbol probabilities distinguish distinct posteriors. Every word has positive conditional probability for each past.

For the coordinate $x=2\E[i\mid H]$ the posterior after seeing $a$
satisfies
\[
 x'=\frac{2at+tx}{1+atx/2}.
\]
On $|x|\le2$ this has absolute value at most $4t/(1-t)<1$.
The sum of the absolute power series coefficients is at most
$3t/(1-t/2)<1/64$. The preceding posterior already has coordinate
of modulus below one, so a second update gives $|x'|<1/64$.
Thus we may take $s=1/64$ in
\eqref{eq:smallfilter}, using the $+1$ state as the first coordinate.
Choose $b=1/13$, $z=1/32$, $y=4$. The two numerical requirements
become
\[
 32^{1/13}\frac{33}{31}<\sqrt2,\qquad
 \beta=4^{-1/13}\frac{62/63+1/15}{62/63}<0.97.
\]

For the paired generator label the four hidden pairs by
$v=(i,j,ij)$. With the Pauli matrices $\boldsymbol\sigma=(X,Y,Z)$
take
\[
 R_v=\tfrac12(I+v\cdot\boldsymbol\sigma/2),\qquad
 F_v=\tfrac14(I+2v\cdot\boldsymbol\sigma).
\]
The scalar product of distinct labels is $-1$ and $v\cdot v=3$.
This proves trace duality. The $R_v$ are positive with trace one,
and $\|F_v\|_{\rm op}\le(1+2\sqrt3)/4<9/8$.
Every entry of a paired output matrix differs from $1/16$ by at
most $(6t+9t^2)/16$. Thus the Choi matrix in~\eqref{eq:generation}
differs from $I_4/8$ in operator norm by at most
$(9/8)(6t+9t^2)<1/8$. All inequalities are strict.

In particular, for every $k$ the optimal whole costs are $k$ bits
and $\lceil k/2\rceil$ qubits whenever
\[
             \varepsilon\ \ge\ 2k(\log 3)\,(0.97)^k .
\]
A different reader gives a much smaller bound for moderate $k$.
It also shows exactly how the error first appears.

\subsection{How close can one qubit get?}

Keep the model \eqref{eq:binary}, now with $0<t\le1/200$.
Let $S_t$ be the source consisting of two independent copies.

\begin{theorem}\label{thm:twocost}
For the two-stream source, both $\Gc_4(S_t)$ and $\Gq_2(S_t)$ are $4t^{12}+O(t^{13})$ as
$t\downarrow0$. Each lies between $3.7t^{12}$ and $4.6t^{12}$
for $0<t\le1/200$. For $k$ copies
of the original binary stream, $k$ bits or $\lceil k/2\rceil$ qubits
achieve total risk at most $2.3kt^{12}$ throughout this range.
\end{theorem}

At $t=1/200$ and $k=500$ the bound is below $10^{-24}$ nat.
The dimensions are optimal by Corollary~\ref{cor:finite}.
To see why the past matters, any forecast independent of it pays at
least the mutual information between two successive output tuples.
By independence and Pinsker's inequality applied to the displayed
two-symbol table, this is at least $kt^4/2>10^{-7}$ nat here.

\begin{proof}
\emph{A reader with one number per stream.}
Let $X$ be the conditional mean of the next sign. It equals $t$
times the hidden mean. After observing $a=\pm1$ its new value is
\[
 g_a(X)=a t^2+\frac{bX}{1+aX},\qquad b=t(1-t).
\]
Replace this by the affine update
$\widehat X'=a(t^2-bt^4)+b\widehat X$.
One bit suffices. Given the old bit $i=\pm1$, draw a new bit with
mean $a(t-bt^3)+bi$. The conditional mean of the stored bit is
$\widehat X/t$. The positive transition matrices contract, so this
gives a stationary causal reader from the remote past. At the cut
use the bit as the hidden state.

For two streams encode the product of these bit laws in the four
states $R_v$ above. The read operation is \eqref{eq:generation}
with $A$ the product of the two stochastic updates. Its entries
differ from $1/4$ by at most $(4t+4t^2)/4$. The Choi matrix thus
differs from $I_4/2$ in norm by at most
$4(9/8)(4t+4t^2)<1/2$. This gives a channel for each input pair.
The stored state already has the form needed for generation.
Use a classical bit for any leftover stream.

\emph{Cost over the whole future.}
Starting with $|X|\le t$ gives $|g_a(X)|\le2t^2$, and a second
update gives $|X|\le1.02t^2$ in stationarity. Also
$|X-at^2|\le1.02t^3$ when $a$ was the last sign, by the recursion.
In particular
\[
 \left|\frac{X^2}{1+aX}-t^4\right|
 \le |X^2-t^4|+\frac{|X|^3}{1-|X|}
 \le (2+O(t))t^5\le 2.1t^5
\]
for either new sign $a$, since $|X|=t^2+O(t^3)$.
The omitted term in the update has this size times $b$. Summing
the geometric series in $b$, with $b/(1-b)\le t$, gives
$|X-\widehat X|\le (2+O(t))t^6$ and in particular at most $2.1t^6$.

For a finite future word let $W_\pm$ be its probabilities from
the two hidden states and set $Z=(W_+-W_-)/(W_++W_-)$.
Prepending $a$ sends $Z$ to $t(a+Z)/(1+atZ)$, by \eqref{eq:binary}.
Starting from zero this keeps $|Z|\le1.02t$ and gives
$|Z|\le t(1+O(t))$ uniformly in the horizon. Relative to the
stationary word law the two densities are $1+XZ/t$ and
$1+\widehat X Z/t$. Both exceed $1-2t^2$. Taylor's formula for
$u\log u$ bounds the divergence by the mean squared density
difference divided by $2(1-2t^2)$. This is at most $2.3t^{12}$
and at most $(2+O(t))t^{12}$. Independence adds the costs.

\emph{Why four coordinates cannot do better.}
For the lower bound consider any device of either size with risk
at most $6t^{12}$. Higher risks already exceed the proposed
lower bound. Work in $L^2$ of the two true pasts $H$.
Write $X_i$ for the two true next-sign means, $q_i$ for the
predictions, and $q_{12}$ for the predicted mean of the product.
Put $e_i=q_i-X_i$. Pinsker's inequality for the next pair gives
\[
 \|e_1\|_2+\|e_2\|_2+\|q_{12}-X_1X_2\|_2=O(t^6).
\]
All three predictions and the constant one belong to the space $U$
spanned by the real coordinates of the memory law or density
matrix. Its dimension is at most four. By
Lemma~\ref{lem:causal-update}, appending any fixed symbol pair
$c=(c_1,c_2)$ takes functions in $U$ back into $U$.

Write $A_i,B_i,C_i$ for the most recent three signs in stream $i$,
newest first. The recursion gives
$X_i=t^2 A_i+t^3 B_i+O(t^4)$ uniformly. The four functions
$1,X_1/t^2,X_2/t^2,X_1X_2/t^4$ are orthogonal by independence
and symmetry, and have norms tending to one. Replacing the means
and product by their predictions changes each in $L^2$ by $O(t^2)$
or less. The four new functions therefore form a basis of $U$,
with Gram matrix tending to the identity. For
$L_i=A_iB_i-\E A_iB_i$, sign symmetry in stream $i$ and independence
give exact orthogonality to the original four functions. Hence
\[
 |\E L_i u|\ll t^2\|u\|_2\qquad (u\in U).
\]
Indeed the coefficient norm in the perturbed basis is at most
twice the function norm for small $t$.

The function
$u(H)=q_i(Hc)-c_i(t^2-bt^4)-bq_i(H)$ belongs to $U$ and has
norm $O(t^6)$. To see this, $e_i(Hc)$ has norm $O(t^6)$ since the
conditional probability of $c$ is $1/4+O(t^2)$ and the law is
stationary. The true update satisfies, uniformly,
\[
 X_i(Hc)-c_i(t^2-bt^4)-bX_i(H)
 =-c_i b\left(\frac{X_i^2}{1+c_iX_i}-t^4\right)
 =-2c_i t^6 A_iB_i+O(t^7).
\]
Taking the inner product with $L_i$ now yields
$\E L_i e_i(Hc)=2c_i t^6+O(t^7)$, since $\E A_iB_i=t^2$.
Multiply by $c_i$, average over the four extensions and use
stationarity. Replacing uniform extension weights by the true
ones costs $O(t^8)$ by the norm bound. Removing the centering
costs the same. Thus
\[
 \E e_i(H) A_iB_i C_i=2t^6+O(t^7).
\]

Finally let $Y_i$ be the next signs and
$F=\sum_i A_iB_iC_iY_i$. Write $P,Q$ for their true and predicted
joint laws conditional on $H$. For $\lambda=2t^6$, the relative
entropy inequality with test $-\lambda F$ gives
\[
 \KL(P\Vert Q)\ge \lambda(\E_Q F-\E_P F)
             -\tfrac12\lambda^2\E_Q F^2-O(\lambda^3).
\]
This follows by tilting $Q$ and expanding the exponential, since
$|F|\le2$. On averaging, the difference of means is
$4t^6+O(t^7)$, and $\E_H\E_Q F^2=2+O(t^4)$ by the bound on
$q_{12}$. This proves the matching lower bound already on the
first pair.

\emph{Numerical bounds without a limiting argument.}
Here are the error margins for $t\le1/200$. The recursion gives
$|X_i-t^2A_i-t^3B_i|\le 2.1t^4$, by replacing the preceding
$X_i$ by $t^2 B_i$. Indeed $b x/(1+A_i x)$ has derivative
at most $t$ on $|x|\le1.02t^2$. Replacing $x$ costs at most
$1.02t^4$, and replacing $b t^2 B_i/(1+A_i t^2 B_i)$ by $t^3 B_i$
costs at most $(1+t)t^4/(1-t^2)$. Thus
$|X_i^2-t^4-2t^5A_iB_i|\le(4.2+1.02^2)t^6$. The denominator
$1+c_i X_i$ adds at most $1.07t^6$ to this last error. The
remainder in the true update after $-2c_it^6 A_iB_i$ is therefore
at most $8.5t^7$, including $2t^7$ from $b-t$.

Each prediction error is at most $3.5t^6$ in norm by Pinsker.
The basis perturbation has operator norm at most
$3.5t^2\sqrt{1+2t^4}<3.6t^2$ and the original basis vectors have
norms at least $(1-1.02t)^2$. Thus $|\E L_i u|\le7.2t^2\|u\|_2$.
Since $|4P(c\mid H)-1|\le2.1t^2$, the extended error has norm
at most $7.1t^6$, giving $\|u\|_2\le10t^6$. Hence the error in
$\E e_i A_iB_iC_i$ relative to $2t^6$ is at most
\[
 (8.5+3.5)t^7+72t^8+2t^{10}+(1+2.1)7.1t^8 < 14t^7 .
\]
Here the terms come from the recursion, the fitted four coordinates,
$\E L_i^2=1-t^4$, and the centering and change of weights.
Finally $\E_H\E_Q F^2\le2+2.1t^4$, and the exponential remainder is
at most $2\lambda^3$ by $|F|\le2$. The lower bound is at least
$(4-56t-4.2t^4-16t^6)t^{12}\ge3.7t^{12}$.
\end{proof}

\subsection{A four-symbol signal with an exact reset}

For comparison, let the visible symbols form a stationary Markov
chain with transition matrix $P=(I+3J)/4$ on four labels.
Its two-symbol table $P/4$ has rank four. It fits the positive
hidden-source model: with $A=(I+J)/2$, use
$T_a(i,j)=A(i,a)A(a,j)$. After observing $a$ the hidden law is row
$a$ of $A$ and the next symbol follows row $a$ of $A^2=P$.

A classical recorder keeps the last symbol. A quantum recorder
prepares $R_a$ from the preceding example, labeling symbols by
the four vectors $v$. To generate, measure with effects $R_b/2$
and on outcome $b$ prepare $R_b$. These effects sum to $I$ and
$\tr(R_a R_b)/2$ equals $7/16$ for $a=b$ and $3/16$ otherwise.
Thus both continuations are exact. By~\eqref{eq:rankcost},
$2k$ classical bits and $k$ qubits are optimal for every $k$
and every finite tolerance, including zero. This simpler example
needs no approximation while reading. It does not exhibit the
persistent dependence on earlier observations in~\eqref{eq:binary}.

\iflongversion
\section{Constructing finite memories}\label{sec:universal}
\label{sec:universal-upper}

We first treat a single stream. Only changes in the hidden-state
distribution that affect the probability of some future word
need to be retained.
\begin{theorem}\label{thm:universal-upper}
Let $S$ have $n\ge2$ hidden states and a finite alphabet $\mathcal A$,
with every symbol matrix strictly positive and their sum stochastic.
If $m=\rho_S-1\ge1$, there are source-dependent $C_S,c_S>0$ such that,
for every $D\ge n$,
\[
 G_D^\diamond(S)\le C_Se^{-c_Sr_D^{1/m}},
 \qquad \diamond\in\{\mathrm{cl},\mathrm q\}.
\]
If $\rho_S=1$, the observed process is iid and one state or dimension
is exact. In particular every positive $n$-state source admits the
exponents $D^{1/(n-1)}$ and $D^{2/(n-1)}$.
The devices are causal and stationary, apply one fixed update for
each observed symbol, and generate on the same register at every cut.
\end{theorem}

\paragraph{Idea of the proof.}
The exact posterior may take infinitely many values. Its update is a
ratio of linear functions, while the average state of a memory
updates linearly. The device stores the means of the monomials of degree
at most $K$ in $m$ coordinates of the posterior. After one more
observation, each monomial of the new coordinates is a power series in
the old ones, and dropping the terms of degree above $K$ leaves a
linear update of the stored monomials. There are about $K^m$
monomials, so they fit a memory with $r_D\approx K^m$, and the
dropped terms have size $e^{-cK}$. This gives the rate.

Three points need care. First, the power series must have small
coefficients for the linear update to be a valid stochastic map or
quantum channel. This holds after a block of $b_0$ symbols, because
the posterior then depends only weakly on where it started. The
device therefore updates its monomials once per block and keeps the
symbols of the current block in a buffer. Second, a stationary device
has no clock, so the position inside the block is itself stored, as
the length of the buffer. Third, the device must generate from what
it has stored: at the cut it measures an approximate hidden state and
then runs the source exactly. The six steps of the proof take these
points in order.

The buffer and block labels multiply the memory size by a factor that
depends only on the source. With block length $b_0=b_0(S)\ge n$, the
labels are
\begin{equation}\label{eq:general-tag-cost}
 \mathcal U=\mathcal A^{b_0},\quad
 \mathcal W=\bigcup_{j=b_0}^{2b_0-1}\mathcal A^j,\quad
 H_S=|\mathcal U||\mathcal W|
   =|\mathcal A|^{b_0}\sum_{j=b_0}^{2b_0-1}|\mathcal A|^j.
\end{equation}
Here $u\in\mathcal U$ is the last completed block and
$w\in\mathcal W$ is the buffer. A register of $N$ states or dimension
$d$ for the monomials therefore costs $H_SN$ classical states or
quantum dimension $H_Sd$ in total. Generation uses $n$ of these
states or vectors again; no extra memory is added for it.

\begin{proof}
Write $\Delta$ for the hidden simplex and
$\mathcal F_w(x)=xT_w/(xT_w\mathbf1)$, with matrices in chronological order.
\emph{1. Keep only directions that affect the future.}
Define spaces of real rows, including the empty word, by
\[
 \mathcal V=\operatorname{span}\{\pi T_w:w\in\mathcal A^*\},\qquad
 \mathcal Z=\{\zeta:\zeta T_w\mathbf1=0\text{ for every }w\},
 \qquad I_0=\mathcal V\cap\mathcal Z.
\]
Both $\mathcal V$ and $\mathcal Z$ are right-invariant under every $T_a$.
The map $\zeta\mapsto(\zeta T_v\mathbf1)_v$ on $\mathcal V$ has
kernel $I_0$ and the row span of the word-probability matrix as its
image, so
\[
 \rho_S=\dim\mathcal V-\dim I_0,\qquad
 V_0=\{\zeta\in\mathcal V:\zeta\mathbf1=0\},\qquad
 \dim(V_0/I_0)=\rho_S-1.
\]
The empty word gives $I_0\subseteq V_0$; $\pi\mathbf1=1$ gives
$\dim V_0=\dim\mathcal V-1$.
If $\rho_S=1$, the quotient is generated by $\pi$ and
$\pi T_a\equiv s_a\pi\pmod{I_0}$, where $s_a=\pi T_a\mathbf1$.
Right invariance gives $\pi T_w\mathbf1=\prod_js_{a_j}$.
Thus the output is iid and has a one-state exact generator.
Henceforth $m=\rho_S-1\ge1$. Choose linear maps
\[
 \Pi:\mathbb R^n\longrightarrow\mathbb R^m,\quad
 \Lambda:\mathbb R^m\longrightarrow V_0,\quad
 \Pi\Lambda=I,\quad \ker\Pi\cap V_0=I_0.
\]
Put $L_\Pi=\|\Pi\|_{1\to1}$, $\lambda_j=\Lambda e_j$ and
$L_\Lambda=\max_j\|\lambda_j\|_1=\|\Lambda\|_{1\to1}$, so $L_\Pi L_\Lambda\ge1$.
Both word-generated spans stabilize within dimension $n$, so the maps
are obtained by finite linear algebra from the known source. Finite-past
posteriors are normalized $\pi T_w$; their martingale limits, the
full-past posteriors, remain in $\mathcal V$.
If $x,y\in\mathcal V\cap\Delta$ and $x-y\in I_0$, then
\begin{equation}\label{eq:general-future-equivalence}
 P_x=P_y,\qquad
 \mathcal F_w(x)-\mathcal F_w(y)
   =\frac{(x-y)T_w}{xT_w\mathbf1}\in I_0.
\end{equation}
The denominators agree because all future word probabilities agree;
right invariance gives the second identity.

\emph{2. Forget earlier hidden states uniformly.}
Set
\[
 \vartheta=\min_{a,i,i',j}\frac{T_a(i,j)}{T_a(i',j)},\quad
 \beta=\min\{\vartheta^2,1/2\},\quad
 \mu=\min_{a,i,j}\frac{T_a(i,j)}{(T_a\mathbf1)_i},\quad
 \varepsilon_\ell=2(1-\beta)^\ell.
\]
For a word $w=a_1\cdots a_\ell$, write
$h^{(k)}=T_{a_{k+1}}\cdots T_{a_\ell}\mathbf1$ and
\[
 S_k=\operatorname{diag}(h^{(k-1)})^{-1}
             T_{a_k}\operatorname{diag}(h^{(k)}).
\]
These matrices are stochastic. The definition of $\vartheta$ gives
$T_{a_k}(i,j)\ge\vartheta T_{a_k}(i',j)$ and, after summation,
$h^{(k-1)}_{i'}/h^{(k-1)}_i\ge\vartheta$. Hence every row of $S_k$
dominates $\beta S_k(1,\cdot)$: zero-mass row differences contract
in $\ell^1$ by at most $1-\beta$.
The rows of
$S_1\cdots S_\ell=\operatorname{diag}(T_w\mathbf1)^{-1}T_w$ are
$\mathcal F_w(e_i)$, with pairwise distance at most $\varepsilon_\ell$.
The final factor has entries at least $\mu$. Taking convex combinations
of the product rows gives, for $x,y\in\Delta$ and nonempty $w$,
\begin{equation}\label{eq:general-real-contraction}
 \mathcal F_w(x)_i\ge\mu,\qquad
 \|\mathcal F_w(x)-\mathcal F_w(y)\|_1\le\varepsilon_{|w|}.
\end{equation}
In particular every past $H=(\ldots,h_{-1},h_0)$ has a canonical
posterior version
\begin{equation}\label{eq:canonical-posterior}
 \widehat p(H)=\lim_{\ell\to\infty}\mathcal F_{h_{-\ell+1:0}}(\pi).
\end{equation}
Two approximants sharing their last $\ell$ symbols differ by at most
$\varepsilon_\ell$, so this limit is uniform and past-measurable.
It belongs to $\mathcal V\cap\Delta$, has coordinates at least $\mu$,
and satisfies $\widehat p(Ha)=\mathcal F_a(\widehat p(H))$ by continuity.
The finite-past approximants are the source's conditional hidden rows;
martingale convergence identifies this version with $p_H$ almost surely.
Use this version in the ideal coordinates below.

\emph{3. Use small local coordinates.}
Fix
\begin{equation}\label{eq:general-block-choice}
 \delta=\frac{\mu}{8mL_\Lambda},\qquad b_0\ge n\text{ with }
 \varepsilon_{b_0}\le\frac{\mu}{128mL_\Pi L_\Lambda},\qquad \varrho=1/4.
\end{equation}
For $u\in\mathcal U$ set $c_u=\mathcal F_u(\pi)\in\mathcal V$ and
$x_u(z)=c_u+\delta\Lambda z$. At a block boundary following $u$, a true
posterior $y$ has coordinate $z=\Pi(y-c_u)/\delta$ satisfying
\begin{equation}\label{eq:general-chart-radius}
 \|z\|_1\le L_\Pi\varepsilon_{b_0}/\delta\le1/16.
\end{equation}
The lift $y'=x_u(z)$ lies in $\mathcal V\cap\Delta$ since
$\|\delta\Lambda z\|_1\le\mu/(128m)$ and $c_u\ge\mu$. Its difference
from $y$ lies in $I_0$, so \eqref{eq:general-future-equivalence} gives
the next coordinate
\[
 G_{uv}(z)=\Pi\bigl(\mathcal F_v(c_u+\delta\Lambda z)-c_v\bigr)/\delta,
 \qquad |u|=|v|=b_0.
\]
For its Taylor coefficients write
\[
 h_\ell=(T_v\mathbf1)_\ell,\quad R_\ell=e_\ell T_v/h_\ell,\quad
 q=c_u\cdot h,\quad f=\mathcal F_v(c_u),
\]
and define row vectors $C_j$ and scalars $\gamma_j$ by
\[
 C_j=\frac{\sum_\ell\lambda_j(\ell)h_\ell(R_\ell-f)}q,
 \qquad\gamma_j=\frac{\delta\lambda_jh}q.
\]
Direct affine division gives
\begin{equation}\label{eq:general-chart-rational}
 \mathcal F_v(c_u+\delta\Lambda z)
   =f+\frac{\delta\sum_jC_jz_j}{1+\gamma\cdot z},\qquad
 G_{uv}(z)=\frac{\Pi(f-c_v)}{\delta}+
                  \frac{\sum_j\Pi(C_j)z_j}{1+\gamma\cdot z}.
\end{equation}
Since $q\ge\mu h_\ell$ and $\|R_\ell-f\|_1\le\varepsilon_{b_0}$,
\[
 \sum_j|\gamma_j|\le\frac{\delta mL_\Lambda}{\mu}=\frac18,\quad
 \|C_j\|_1\le\frac{L_\Lambda\varepsilon_{b_0}}{\mu},\quad
 \|\Pi(f-c_v)\|_1\le L_\Pi\varepsilon_{b_0}.
\]
The denominator has no zero on the closed complex polydisc $|z_j|\le4$.
If $\|\cdot\|_{\mathrm A}$ is the sum of absolute Taylor coefficients,
its geometric expansion on the unit polydisc proves
\begin{equation}\label{eq:general-small-coefficients}
 q_0:=\sum_{i=1}^m\|G_{uv,i}\|_{\mathrm A}
 \le\frac{L_\Pi\varepsilon_{b_0}}{\delta}+
       \frac{8mL_\Pi L_\Lambda\varepsilon_{b_0}}{7\mu}
 =\frac{64mL_\Pi L_\Lambda\varepsilon_{b_0}}{7\mu}\le\frac1{14}.
\end{equation}
\emph{4. Implement the truncated moments.}
Retain the monomials $z^\alpha$, $1\le|\alpha|\le K$, in
$m$ variables. Their number is
\begin{equation}\label{eq:general-moment-count}
 N_K=\binom{K+m}{m}-1.
\end{equation}
Their ideal absolute sum is at most
$\prod_j(1-|z_j|)^{-1}-1\le(1-\|z\|_1)^{-1}-1\le1/15$.
Expand $G_{uv}(z)^\alpha=\sum_\nu a_{uv,\alpha\nu}z^\nu$.
Take constant coefficient $\mathsf u_\alpha=a_{uv,\alpha0}$ and affine matrix
$\mathsf M_{\alpha\nu}=a_{uv,\alpha\nu}$ for $1\le|\nu|\le K$.
With $q_i=\|G_{uv,i}\|_{\mathrm A}$, absolute convolution gives
\begin{equation}\label{eq:general-affine-mass}
 U+S\le\sum_{\alpha\ne0}\prod_iq_i^{\alpha_i}
 =\prod_i(1-q_i)^{-1}-1\le\frac{q_0}{1-q_0}\le\frac1{13}<\frac13.
\end{equation}
Here $U=\sum|\mathsf u_\alpha|$, $S=\sum|\mathsf M_{\alpha\nu}|$; the last step
uses $\prod_i(1-q_i)\ge1-\sum_iq_i$.
Lemma~\ref{lem:affine-physical} supplies stochastic maps $K_{u,v}$ on
$N=2^\ell$ labels if $N_K\le N-1$, or CPTP maps $\mathcal K_{u,v}$
on dimension $d=2^\ell$ if $N_K\le d^2-1$. Pad unused Walsh or
Pauli features by zero. On every input the maps
have a uniform-preparation component of weight at least $2/3$ and
contract nonconstant coordinates by $S\le1/3$.
Since $|z_j|\le1/16<\varrho$, omitted degrees satisfy
\begin{equation}\label{eq:general-moment-tail}
 \|\tau_{uv}(z)\|_1
 \le \varrho^{K+1}\sum_{1\le|\alpha|\le K}\sum_{|\nu|>K}|a_{uv,\alpha\nu}|
 \le e_K:=\tfrac13\varrho^{K+1}.
\end{equation}
\emph{5. One update per symbol, and a stationary device.}
The memory consists of the label $(u,w)$ of \eqref{eq:general-tag-cost}
and a register for the monomials. Here $u$ is the last completed block
and $w$ is the buffer, with $b_0\le|w|\le2b_0-1$. When a symbol $a$ is
read and $|w|<2b_0-1$, the device appends $a$ to $w$. Otherwise it
splits $wa=vw'$ into two halves of length $b_0$, applies $K_{u,v}$ or
$\mathcal K_{u,v}$ to the register, and replaces $(u,w)$ by $(v,w')$.
We call this a \emph{block update}. The classical rule is a stochastic
matrix. The quantum rule measures the label, applies the map that the
label selects, and writes the new label; it is a channel on every
input.

These rules have a stationary realization. Choose a position $J_0$
uniform on $\{0,\ldots,b_0-1\}$, independent of the source and of all
the device's randomness, and set
\begin{equation}\label{eq:counted-phase-tags}
 J_t=(J_0+t)\bmod b_0,\quad s_t=t-b_0-J_t,\quad
 u_t=X_{s_t-b_0+1:s_t},\quad w_t=X_{s_t+1:t}.
\end{equation}
Thus $J_t$ is the position inside the current block, $s_t$ is the end
of the last block that has been used, $u_t$ is that block and $w_t$
is the buffer. When $J_t\ne0$ the buffer grows by one symbol. When
$J_t=0$ a block update occurs and $s_t$ advances by $b_0$. The
position is stored as $|w_t|-b_0$, so the device needs no clock and
no record of older symbols.

Fix one alignment of the blocks. Each matrix $K_{u,v}$ has entries at
least $2/(3N)$, so
\[
 K_{u,v}=\tfrac12\mathbf1\nu_N+\tfrac12\widetilde K_{u,v},
 \qquad \nu_N=(1/N,\ldots,1/N).
\]
Apply the first part of Lemma~\ref{lem:stationary-memory} at the
times of block updates, and leave the register unchanged between
them. The resulting register state depends only on the blocks already
used and on independent randomness. Together with the label it is the
whole classical memory.

In the quantum case, for each position $j$ at time $t$, compose the
channels of the last $k$ block updates.
Lemma~\ref{lem:stationary-memory}, with contraction $1/3$, gives a
limit $\sigma_{t,j}$: starting still earlier changes the present
state by at most $2\cdot3^{-k}$. The limit is a measurable function of
the blocks already used and obeys the update rule. Let
$(u_{t,j},w_{t,j})$ be the labels in \eqref{eq:counted-phase-tags}
when $J_t=j$. The state of the whole memory given the past is
\begin{equation}\label{eq:stationary-phase-density}
 \rho_{X_{\le t}}=\frac1{b_0}\sum_{j=0}^{b_0-1}
 |u_{t,j},w_{t,j}\rangle\langle u_{t,j},w_{t,j}|
       \otimes\sigma_{t,j}.
\end{equation}
Different positions have buffers of different lengths, hence
orthogonal labels. The channel for the next symbol sends each term to
the term of the next position, with a block update exactly when one
is due. It therefore maps \eqref{eq:stationary-phase-density} to the
corresponding state one step later. Nothing outside this density
matrix records the position.

The construction commutes with shifts of the observations, of the
device's randomness and of the uniform position, so the classical
joint law is stationary. The randomness is fresh at each step, which
gives the fixed conditional transition probabilities. Given
$X_{\le t}$, the remaining randomness is independent of future
symbols, which proves \eqref{eq:nonanticipating}. In the quantum case
a shift permutes the terms of \eqref{eq:stationary-phase-density} and
shifts their limits, so the state is a stationary measurable function
of the past. The device keeps only the label and the register.

For the error bound, the exact coordinate at the end $s_t$ of the
last used block refers to the posterior given $X_{\le s_t}$, not to
the posterior given the later symbols in the buffer as well. Given
the whole observed past and the position, the symbols in the buffer
do not change the register mean. Its most recent update took place at
$s_t+b_0$, using the block that ended at $s_t$. The buffered
observations select no part of that block's feature update. The exact coordinates follow
\eqref{eq:general-future-equivalence}. The stored means follow an
affine recursion with contraction $\kappa\le1/3$ and error
$\tau\le e_K$ per block. Lemma~\ref{lem:feature-error} therefore
gives, for each position,
\begin{equation}\label{eq:general-boundary-error}
 E\le e_K/(1-1/3)\le\tfrac12\varrho^{K+1}.
\end{equation}
\emph{6. Generation on the same memory, and the error.}
For each label $(u,w)$, expand the posterior at the cut as a function
of the stored coordinate:
\[
 \mathcal F_w(c_u+\delta\Lambda z)=f+\sum_{\nu\ne0}h_{uw,\nu}z^\nu,
 \qquad f=\mathcal F_w(c_u)\ge\mu.
\]
Repeating the calculation of Step~3 for $|w|\ge b_0$, without the
factor $\Pi/\delta$, gives
\begin{equation}\label{eq:general-readout-tail}
 \sum_{\nu\ne0}\|h_{uw,\nu}\|_1
 \le\frac{8\delta mL_\Lambda\varepsilon_{b_0}}{7\mu}
 =t_{b_0}:=\varepsilon_{b_0}/7<\mu/2.
\end{equation}
The operators
$O_{uw,i}=f_iI+\sum_{1\le|\nu|\le K}h_{uw,i\nu}P_\nu$
are at least $(\mu/2)I$ and sum to $I$ on every input, because each
nonconstant coefficient vector sums to zero over $i$, also after
truncation. They form a measurement with $n$ outcomes. Walsh signs
give classical readout probabilities with the same properties.

For position $J$, let $y_J$ be the true posterior at the end of the
last used block and $y'_J=x_u(z)$ its representative from Step~3.
Put $p'_J=\mathcal F_w(y'_J)$.
Equation~\eqref{eq:general-future-equivalence} gives
$P_{p'_J}=P_{p_H}$ for the present true posterior $p_H$. The
truncated readout has induced $\ell^1$ norm $B\le t_{b_0}$ and
residual $\epsilon\le t_{b_0}\varrho^{K+1}$. Its mean output
$q_{H,J}$ satisfies
\[
 \|q_{H,J}-p'_J\|_1\le\tfrac32t_{b_0}\varrho^{K+1},\qquad
 q_{H,J,i}\ge\mu/2.
\]
At the cut the device performs the measurement selected by its label.
Since $H_S\ge b_0\ge n$, choose $n$ orthogonal vectors $g_i$ of the
memory, or $n$ classical states; on outcome $i$ the cut channel
prepares $g_i$. With $E_1^{\rm gen}=|g_1\rangle\langle g_1|+\Pi_\perp$
and $E_i^{\rm gen}=|g_i\rangle\langle g_i|$ for $i>1$, the device then
runs the source exactly:
\[
 \mathcal G_a(X)=\sum_{i,j=1}^nT_a(i,j)
                    \tr(E_i^{\rm gen}X)|g_j\rangle\langle g_j|.
\]
These maps are completely positive and their sum is trace preserving
on the whole memory. Classically, use the exact transitions on the
chosen states and any valid rows elsewhere. Generation uses no memory
beyond what was already counted.

After averaging over the device's randomness,
$Q_H=b_0^{-1}\sum_JP_{q_{H,J}}$. For each position $J$ apply
Lemma~\ref{lem:feature-error} to the prior $p'_J$, with
$(\tau,\kappa,B,\epsilon,\mu_{\rm read})=
(e_K,1/3,t_{b_0},t_{b_0}\varrho^{K+1},\mu/2)$.
Convexity over the positions then gives the bound for the entire
future,
\[
 \mathcal R\le\frac{9t_{b_0}^2}{2\mu}\,\varrho^{2K+2}.
\]
For one fixed alignment of the blocks the device is periodic, not
stationary. Mixing uniformly over the $b_0$ alignments makes it
stationary, and the error bound holds for each alignment.

Finally choose the largest power of two $N\le D/H_S$ or $d\le D/H_S$;
for large $D$ they exceed $D/(2H_S)$.
Since $N_K+1\le(K+1)^m$, choose
$K+1=\lfloor N^{1/m}\rfloor$ classically or
$K+1=\lfloor d^{2/m}\rfloor$ quantumly. The capacity conditions hold,
and these powers give the asserted exponents. For the finitely many
remaining $D\ge n$, the constant forecast $P_\pi$ and an exact $n$-state
generator have risk at most $\max_i\log(1/\pi_i)$.
Increasing $C_S$ covers them. Padding unused states or dimensions
with valid maps gives devices for every prescribed budget.
\end{proof}
\section{Limits of finite-memory forecasts}\label{sec:lower}

This section proves one lower bound for positive invertible sources
whose matrix of word probabilities has rank equal to their hidden-state count.
Sections~\ref{sec:thick} and~\ref{sec:two-state} verify this condition
and apply the bound.

The argument compares two tables of numbers. Fix an earlier past,
some words $u_i$ that may be observed next, some words $v_j$ that may
be observed after them, and some words $w_\iota$ that may be generated
after the cut. The true table lists the probability of $w_\iota$ after
$u_iv_j$. The device's table lists its own probabilities. The device's
table has rank at most $r_D$, because its forecasts pass through its
memory after $u_i$. If the true table is far from every table of that
rank, the device must err.

\subsection{Two sets of conditional distributions}

Let $\Delta$ be the simplex of probability rows and $\Delta^{*}$ the
simplex of nonnegative columns with entry sum one. A word
$w=a_1\cdots a_k$ has matrix $T_w=T_{a_1}\cdots T_{a_k}$. It acts on
$\Delta$ by the posterior update $\mathcal F_w$ and on $\Delta^{*}$ by
\[
 \mathcal F_w^{*}(h)=\frac{T_wh}{\mathbf1^{\mathsf T}T_wh}.
\]
The column $T_w\mathbf1$ lists the probability of $w$ from each hidden
state, so $\mathcal F_w^{*}(\mathbf1/n)$ is this likelihood column
scaled to sum one. Define
\begin{equation}\label{eq:posterior-sets}
 \Omega_{\to}=\bigcap_{k\ge1}\ \bigcup_{|w|=k}\mathcal F_w(\Delta),\qquad
 \Omega_{\leftarrow}=\bigcap_{k\ge1}\ \bigcup_{|w|=k}
          \mathcal F_w^{*}(\Delta^{*}).
\end{equation}
We call $\Omega_\to$ the \emph{posterior set}: it consists of the
hidden-state distributions that arbitrarily long pasts can produce.
We call $\Omega_\leftarrow$ the \emph{likelihood set}: it consists of
the limiting directions of likelihood columns of long words. We use
three facts.

\begin{lemma}\label{lem:sets}
Let every $T_a$ be strictly positive.
\begin{enumerate}
\item There is $\theta\in(0,1)$ such that for all nonempty words $w$,
 all $x,x'\in\Delta$ and all $h,h'\in\Delta^{*}$,
 \begin{equation}\label{eq:open-contraction}
  \|\mathcal F_w(x)-\mathcal F_w(x')\|_1\le2\theta^{|w|},\qquad
  \|\mathcal F^{*}_w(h)-\mathcal F^{*}_w(h')\|_1\le2\theta^{|w|}.
 \end{equation}
\item Both sets are compact, $\mathcal F_w(\Omega_\to)\subset\Omega_\to$
 and $\mathcal F^{*}_w(\Omega_\leftarrow)\subset\Omega_\leftarrow$ for
 every word. The normalized positive left eigenvector of each $T_a$
 lies in $\Omega_\to$, and the normalized positive right eigenvector
 lies in $\Omega_\leftarrow$.
\item With $\mu$ as in \eqref{eq:general-real-contraction},
 $\langle p,h\rangle\ge\mu$ for every $p\in\mathcal F_w(\Delta)$ with
 $w$ nonempty and every $h\in\Delta^{*}$. Every point of
 $\Omega_\to$ and of $\Omega_\leftarrow$ has strictly positive
 entries.
\end{enumerate}
\end{lemma}
\begin{proof}
\emph{1.} The first bound is \eqref{eq:general-real-contraction} with
$\theta\ge1-\beta$. Its proof uses only positivity of each factor:
the matrices $S_k$ there are stochastic because
$h^{(k-1)}=T_{a_k}h^{(k)}$ by definition, and the normalization of
$\sum_aT_a$ is not used. The map $\mathcal F^{*}_w$ is the posterior
update of the transposed matrices along the reversed word, so the
same proof gives the second bound with the constant $\beta^{*}$ of the
transposes. Take $\theta=\max\{1-\beta,1-\beta^{*}\}$.

\emph{2.} Each union in \eqref{eq:posterior-sets} is a finite union of
compact sets, and the unions decrease with $k$ because
$\mathcal F_{aw}(\Delta)\subset\mathcal F_w(\Delta)$. If
$p\in\mathcal F_{w'}(\Delta)$, then
$\mathcal F_w(p)\in\mathcal F_{w'w}(\Delta)$; letting $|w'|$ grow gives
invariance. A normalized left eigenvector $\ell_a$ satisfies
$\ell_a=\mathcal F_{a^k}(\ell_a)$ for every $k$. The statements for
$\Omega_\leftarrow$ are the same.

\emph{3.} By \eqref{eq:general-real-contraction} the entries of $p$
are at least $\mu$, and the entries of $h$ sum to one. In the same
way the entries of $\mathcal F^{*}_a(h)$ are at least
$\min_{i,j}[T_a(i,j)/(\mathbf1^{\mathsf T}T_a)_j]>0$.
\end{proof}

\subsection{The rank of a device's forecasts}

\begin{lemma}[Forecast tables]\label{lem:forecast-rank}
Fix an admitted device, classical or quantum, and a cut. Let
$u_1,\dots,u_M$ be distinct words of one length $\ell_1$, let
$v_1,\dots,v_{M'}$ be distinct words of one length $\ell_2$, and let
$w_1,\dots,w_k$ be distinct words of one length. For almost every
past $H_0$ ending $\ell_1+\ell_2$ symbols before the cut, put
\[
 X_{i,(j,\iota)}=P_{p_H}(w_\iota),\qquad Y_{i,(j,\iota)}=Q_H(w_\iota),
 \qquad H=H_0u_iv_j .
\]
These are the true and the generated probabilities that the future
begins with $w_\iota$. Then
\begin{equation}\label{eq:forecast-rank-bound}
 \rank Y\le r_D,\qquad
 \E\bigl[\KL(P_{p_H}\Vert Q_H)\mid H_0\bigr]
 \ge\frac{\varpi_0}{2}\,\|X-Y\|_F^2,
\end{equation}
where $\varpi_0=\min_{i,j}\Pr(u_iv_j\mid H_0)$ and the expectation is
over the $\ell_1+\ell_2$ symbols between $H_0$ and the cut.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:causal-update}, for almost every $H_0$ and all
words, the conditional mean memory at $H$ is $\xi_{H_0}K_{u_i}K_{v_j}$,
or $\Phi_{v_j}(\Phi_{u_i}(\rho(H_0)))$. The generated law is linear in
this mean memory, through the fixed cut channel and the generator.
Hence there are columns $c_w\in\mathbb R^D$, or Hermitian matrices
$E_w$, depending only on the generated word, with
\[
 Y_{i,(j,\iota)}=\bigl\langle\xi_{H_0}K_{u_i},\,K_{v_j}c_{w_\iota}\bigr\rangle
 \quad\text{or}\quad
 Y_{i,(j,\iota)}=\tr\bigl[\Phi_{u_i}(\rho(H_0))\,
          \Phi_{v_j}^{*}(E_{w_\iota})\bigr].
\]
The first factor depends only on the row and lies in a real space of
dimension $D$, respectively $D^2$. This proves the rank bound.

For each pair $(i,j)$, restricting both laws to a block of length $|w_1|$ cannot increase the divergence. Pinsker's inequality in nats then
gives
\[
 \KL(P_{p_H}\Vert Q_H)\ge\frac12\Bigl(\sum_{w}
   |P_{p_H}(w)-Q_H(w)|\Bigr)^2
 \ge\frac12\sum_{\iota=1}^k\bigl(X_{i,(j,\iota)}-Y_{i,(j,\iota)}\bigr)^2 ,
\]
where the first sum is over all words of the common length of the
$w_\iota$. The events $u_iv_j$ are disjoint. Summing over them with their
conditional probabilities gives the second bound.
\end{proof}

No assumption on the device enters beyond the model of
Section~\ref{sec:model}. The past $H_0$ is fixed before the bound is
applied, and only the resulting number is averaged over $H_0$.

\subsection{Recovering the probability of an observed word}

The next identity turns forecasts into a kernel that depends on the
source only through $\Omega_\to$ and $\Omega_\leftarrow$.

\begin{lemma}[Reciprocal word probabilities]\label{lem:reciprocal}
Let $w_1,\dots,w_n$ be words of one common length whose columns
$g_\iota=T_{w_\iota}\mathbf1$ form an invertible matrix
$G=[g_1\ \cdots\ g_n]$. Let $v$ be a word with $T_v$ invertible and put
$\alpha(v)=G^{-1}T_v^{-1}\mathbf1$. Then for every $p\in\Delta$,
\begin{equation}\label{eq:reciprocal}
 \sum_{\iota=1}^n\alpha_\iota(v)\,\frac{pT_vT_{w_\iota}\mathbf1}{pT_v\mathbf1}
 =\frac1{pT_v\mathbf1},\qquad
 \|\alpha(v)\|_2\le\sqrt n\,\|G^{-1}\|_2\,
     \bigl(\max_a\|T_a^{-1}\|_2\bigr)^{|v|}.
\end{equation}
\end{lemma}
\begin{proof}
$\sum_\iota\alpha_\iota(v)T_vg_\iota=T_vG\alpha(v)=\mathbf1$ and $p\mathbf1=1$.
The norm bound uses $\|\mathbf1\|_2=\sqrt n$.
\end{proof}

The fractions in \eqref{eq:reciprocal} are the probabilities of the
next words $w_\iota$ after a posterior $p$ and an observed word $v$. A
fixed combination of these forecasts therefore equals the reciprocal
of the probability of $v$.

\subsection{A test for insufficient memory}

For finite sets $\mathcal P\subset\Omega_\to$ and
$\mathcal B\subset\Omega_\leftarrow$ with the same number $M$ of
points, define the $M\times M$ matrix
\begin{equation}\label{eq:reciprocal-matrix}
 \mathsf R(\mathcal P,\mathcal B)
 =\Bigl[\frac1{\langle p,h\rangle}\Bigr]_{p\in\mathcal P,\,h\in\mathcal B}.
\end{equation}
Here $\langle p,h\rangle$ is a scaled likelihood. For a normalized
word likelihood $h$, it is the probability of the word under $p$
divided by the sum of its probabilities across initial hidden states.
The definition extends to limits of such columns.

\begin{theorem}[Lower bound from test points]\label{thm:nodes}
Let $S$ have $n\ge2$ hidden states, strictly positive invertible
symbol matrices and $\rho_S=n$. There are
constants $c_S>0$ and $\kappa_S\ge2$ with the following property.
Suppose $M$-point sets $\mathcal P\subset\Omega_\to$ and
$\mathcal B\subset\Omega_\leftarrow$ satisfy
\[
 \sigma_{\min}\bigl(\mathsf R(\mathcal P,\mathcal B)\bigr)\ge s>0 .
\]
Then every classical or quantum device with $r_D<M$ has risk at least
$c_S\,(s/M)^{\kappa_S}$.
\end{theorem}

\begin{proof}
\emph{Constants.}
Let $\theta$ and $\mu$ be as in Lemma~\ref{lem:sets}, let
$\varpi=\min_{a,i}(T_a\mathbf1)_i$ and
$\Lambda_{\rm inv}=\max_a\|T_a^{-1}\|_2$. Here
$\Lambda_{\rm inv}\ge1$, because the least singular value of $T_a$ is
at most its spectral radius, which is at most its largest row sum.
Let $E_k=\operatorname{span}\{T_w\mathbf1:|w|=k\}$. Since
$\sum_aT_a\mathbf1=\mathbf1$, we have
$T_w\mathbf1=\sum_aT_{wa}\mathbf1$, so $E_k\subset E_{k+1}$. Also
$E_{k+1}=\sum_aT_aE_k$, so an equality $E_k=E_{k+1}$ persists for all
larger indices. As $\dim E_0=1$, the chain is constant from index
$n-1$ on. The word-probability matrix
$[\pi T_uT_v\mathbf1]_{u,v}$ has rank $n$, so the columns
$T_v\mathbf1$ span $\mathbb R^n$ and $E_{n-1}=\mathbb R^n$. Fix words
$w_1,\dots,w_n$ of length $n-1$ whose columns $g_\iota=T_{w_\iota}\mathbf1$
form an invertible matrix $G$.

\emph{Test words.}
Write $\mathcal P=\{p_i\}$ and $\mathcal B=\{h_j\}$, and let $\ell$ be
the least positive integer with
\begin{equation}\label{eq:node-length}
 \theta^{\ell}\le\frac{s\mu^2}{8M}.
\end{equation}
The threshold is below one, since $s\le\|\mathsf R\|_2\le M/\mu$.
Choose $u_i\in\mathcal A^\ell$ with $p_i\in\mathcal F_{u_i}(\Delta)$
and $v_j\in\mathcal A^\ell$ with
$h_j\in\mathcal F^{*}_{v_j}(\Delta^{*})$. For any $p_0\in\Delta$ put
\[
 p'_i=\mathcal F_{u_i}(p_0),\qquad
 h'_j=\mathcal F^{*}_{v_j}(\mathbf1/n)
     =\frac{T_{v_j}\mathbf1}{\mathbf1^{\mathsf T}T_{v_j}\mathbf1}.
\]
By \eqref{eq:open-contraction},
$\|p'_i-p_i\|_1\le2\theta^\ell$ and $\|h'_j-h_j\|_1\le2\theta^\ell$, so
$|\langle p'_i,h'_j\rangle-\langle p_i,h_j\rangle|\le4\theta^\ell$.
Both pairings are at least $\mu$ by Lemma~\ref{lem:sets}. The matrix
$\mathsf R'=[1/\langle p'_i,h'_j\rangle]$ therefore satisfies
\[
 \|\mathsf R'-\mathsf R(\mathcal P,\mathcal B)\|_2
 \le\frac{4M\theta^\ell}{\mu^2}\le\frac s2,\qquad
 \sigma_{\min}(\mathsf R')\ge\frac s2 .
\]
The words $u_i$ are distinct. Indeed, if $u_i=u_{i'}$ with $i\ne i'$,
then $p'_i=p'_{i'}$ and $\mathsf R'$ has identical rows, contradicting
its positive least singular value. Repeated $v_j$ would similarly
give identical columns.

\emph{The target table.}
Put $Z_{ij}=1/(p'_iT_{v_j}\mathbf1)$. Since
$\mathbf1^{\mathsf T}T_{v_j}\mathbf1\le n$, each column of $Z$ is the
corresponding column of $\mathsf R'$ multiplied by a factor at least
$1/n$. Hence, for every $p_0$,
\begin{equation}\label{eq:node-sigma}
 \sigma_{\min}(Z)\ge\frac s{2n}.
\end{equation}

\emph{Any device.}
Fix a cut and a past $H_0$ ending $2\ell$ symbols before it, with
posterior $p_0=p_{H_0}$. Apply Lemma~\ref{lem:forecast-rank} to the
words $u_i$, $v_j$ and $w_\iota$. By \eqref{eq:source-word-conditioning},
\[
 X_{i,(j,\iota)}=\frac{p'_iT_{v_j}T_{w_\iota}\mathbf1}{p'_iT_{v_j}\mathbf1},
 \qquad
 \Pr(u_iv_j\mid H_0)=p_0T_{u_i}T_{v_j}\mathbf1\ge\varpi^{2\ell}.
\]
Let $\mathsf A$ be the $Mn\times M$ matrix with entries
$\mathsf A_{(j,\iota),j}=\alpha_\iota(v_j)$ and zeros elsewhere. It depends
only on the column words. Lemma~\ref{lem:reciprocal} gives
$X\mathsf A=Z$ and
$\|\mathsf A\|_2=\max_j\|\alpha(v_j)\|_2
 \le\sqrt n\,\|G^{-1}\|_2\Lambda_{\rm inv}^{\ell}$.
Since $\rank(Y\mathsf A)\le\rank Y\le r_D<M$ and $Z$ is $M\times M$,
\[
 \|X-Y\|_F\ge\frac{\|Z-Y\mathsf A\|_F}{\|\mathsf A\|_2}
 \ge\frac{\sigma_{\min}(Z)}{\|\mathsf A\|_2}.
\]
With \eqref{eq:forecast-rank-bound} and \eqref{eq:node-sigma},
\[
 \E\bigl[\KL(P_{p_H}\Vert Q_H)\mid H_0\bigr]
 \ge\frac{s^2}{8n^3\|G^{-1}\|_2^2}
    \Bigl(\frac{\varpi}{\Lambda_{\rm inv}}\Bigr)^{2\ell}.
\]
The right-hand side does not depend on $H_0$. Averaging over $H_0$
and using stationarity gives the same bound for the risk. Every entry of $\mathsf R(\mathcal P,\mathcal B)$ is at most
$1/\mu$, so $s\le\sqrt M/\mu$ and $s\mu^2/(8M)<1$. By the
minimality of $\ell$ in \eqref{eq:node-length}, also when $\ell=1$,
$\theta^{\ell-1}>s\mu^2/(8M)$, so
\[
 \Bigl(\frac{\varpi}{\Lambda_{\rm inv}}\Bigr)^{2\ell}
 \ge\Bigl(\frac{\varpi}{\Lambda_{\rm inv}}\Bigr)^{2}
    \Bigl(\frac{s\mu^2}{8M}\Bigr)^{\kappa_0},\qquad
 \kappa_0=\frac{2\log(\Lambda_{\rm inv}/\varpi)}{\log(1/\theta)} .
\]
The theorem follows with $\kappa_S=\kappa_0+2$ and a constant $c_S$
depending only on the source.
\end{proof}

The theorem reduces a lower bound to a question about two sets and
one kernel: how many points of $\Omega_\to$ and $\Omega_\leftarrow$
can be chosen with the reciprocal matrix well conditioned?
An exponentially small $s$ costs only a constant factor in the
exponent of the final bound.

\section{Optimal memory for two hidden states}\label{sec:two-state}

For two hidden states the simplices are intervals, and
Theorem~\ref{thm:nodes} applies to every invertible source that is
not iid. No condition on the shape of the posterior sets is needed.

\begin{theorem}\label{thm:intrinsic-law}
Let all symbol matrices of a two-hidden-state source $S$ be positive
and invertible. If its stationary observed process is iid, one
classical state or one quantum dimension generates its conditional
future exactly. Otherwise there are source-dependent
$A_S,C_S,c_S>0$ such that, for every $D\ge2$,
\begin{equation}\label{eq:intrinsic-classical}
 e^{-C_Sr_D}\le G_D^\diamond(S)\le A_Se^{-c_Sr_D},
 \qquad\diamond\in\{\mathrm{cl},\mathrm q\}.
\end{equation}
Consequently, as $\varepsilon\downarrow0$, its minimum classical state
count is $\Theta(\log(1/\varepsilon))$ and its minimum quantum
dimension is $\Theta(\sqrt{\log(1/\varepsilon)})$.

The iid alternative occurs exactly when all symbol matrices share a
positive left eigenvector or all share a positive right eigenvector.
\end{theorem}

We use contrast coordinates: a row $p\in\Delta$ has contrast
$x=p_1-p_2$ and a column $h\in\Delta^{*}$ has contrast $z=h_1-h_2$. Then
\begin{equation}\label{eq:two-state-pairing}
 \langle p,h\rangle=\frac{1+xz}2,\qquad
 \|p-p'\|_1=|x-x'|,\qquad \|h-h'\|_1=|z-z'| .
\end{equation}

\begin{lemma}[Test points on an interval]\label{lem:line-nodes}
Let $S$ be a two-state source with positive invertible symbol
matrices. Suppose two symbols have different positive left
eigenvectors, and two symbols have different positive right
eigenvectors. There is $C>0$ such that for every $k\ge1$, with
$q=2^k$, there are $q$-point sets $\mathcal P\subset\Omega_\to$ and
$\mathcal B\subset\Omega_\leftarrow$ with
$\sigma_{\min}(\mathsf R(\mathcal P,\mathcal B))\ge e^{-Cq}$.
\end{lemma}
\begin{proof}
\emph{Slopes.}
In the coordinate $p_1$, the map $\mathcal F_a$ is a ratio of two
affine functions with derivative $\det T_a/(pT_a\mathbf1)^2$, and
$pT_a\mathbf1\le1$. In the coordinate $h_1$, the map
$\mathcal F^{*}_a$ has derivative
$\det T_a/(\mathbf1^{\mathsf T}T_ah)^2$, and
$\mathbf1^{\mathsf T}T_ah\le2$. Put
$\lambda_0=\min_a|\det T_a|/4>0$. For all words $w$,
\begin{equation}\label{eq:two-state-slopes}
 \|\mathcal F_w(p)-\mathcal F_w(p')\|_1\ge\lambda_0^{|w|}\|p-p'\|_1,
 \qquad
 \|\mathcal F^{*}_w(h)-\mathcal F^{*}_w(h')\|_1
 \ge\lambda_0^{|w|}\|h-h'\|_1 .
\end{equation}

\emph{Rows.}
Let $a,b$ be symbols whose normalized left eigenvectors
$\ell_a\ne\ell_b$ differ. By \eqref{eq:open-contraction} the sets
$\mathcal F_{a^N}(\Delta)$ and $\mathcal F_{b^N}(\Delta)$ have diameter
at most $2\theta^N$ and contain $\ell_a$ and $\ell_b$. Fix $N$ so
large that they are disjoint, with distance $g\in(0,1]$ at least. Let
$A=a^N$ and $B=b^N$. For $\omega=(\omega_1,\dots,\omega_k)$ in
$\{A,B\}^k$ put $p_\omega=\mathcal F_{\omega_1\cdots\omega_k}(\ell_a)$.
These points lie in $\Omega_\to$ by Lemma~\ref{lem:sets}. If $\omega$
and $\omega'$ agree in their last $j-1$ blocks and differ in the block
before them, then $p_\omega$ and $p_{\omega'}$ are images, under the
same word of $N(j-1)$ symbols, of one point of
$\mathcal F_A(\Delta)$ and one point of $\mathcal F_B(\Delta)$. By
\eqref{eq:two-state-slopes},
$\|p_\omega-p_{\omega'}\|_1\ge g\lambda_0^{N(j-1)}$. For fixed
$\omega$ there are $2^{k-j}$ such $\omega'$, and
$\sum_{j=1}^k(j-1)2^{k-j}=q-k-1<q$. With contrasts $x_\omega$,
\begin{equation}\label{eq:two-state-gaps}
 \prod_{\omega'\ne\omega}|x_\omega-x_{\omega'}|
 \ge g^{q-1}\lambda_0^{Nq}\ge\bigl(g\lambda_0^{N}\bigr)^{q}.
\end{equation}

\emph{Columns.}
Let $c,d$ be symbols whose normalized right eigenvectors differ. The
same construction, with $\mathcal F^{*}$ and with the first block of a
word applied last, gives points $h_\omega\in\Omega_\leftarrow$ whose
contrasts $z_\omega$ satisfy \eqref{eq:two-state-gaps}, after
enlarging $N$ and decreasing $g$ if necessary.

\emph{The matrix.}
By \eqref{eq:two-state-pairing},
$\mathsf R(\mathcal P,\mathcal B)=2\mathsf K$ with
$\mathsf K_{ij}=1/(1+x_iz_j)$, where $i,j$ index the two families.
Cauchy's determinant \cite[Chapter~I, Section~4, Example~6]{Macdonald}
gives
\[
 \det\Bigl[\frac1{1+x_iz_j}\Bigr]
 =\pm\frac{\prod_{i<i'}(x_i-x_{i'})\prod_{j<j'}(z_j-z_{j'})}
        {\prod_{i,j}(1+x_iz_j)} ,
\]
and the same formula holds after deleting one row and one column.
These identities include zero contrasts by continuity; their
denominators $1+x_iz_j$ remain positive.
The quotient of the two determinants is an entry of the inverse:
\[
 |(\mathsf K^{-1})_{ji}|
 =\frac{\prod_{j'}(1+x_iz_{j'})\ \prod_{i'\ne i}(1+x_{i'}z_j)}
       {\prod_{i'\ne i}|x_i-x_{i'}|\ \prod_{j'\ne j}|z_j-z_{j'}|}
 \le\frac{2^{2q-1}}{(g\lambda_0^N)^{2q}},
\]
since $0<1+xz<2$. Hence
$\|\mathsf K^{-1}\|_2\le q\,2^{2q-1}(g\lambda_0^N)^{-2q}$ and
$\sigma_{\min}(\mathsf R(\mathcal P,\mathcal B))\ge e^{-Cq}$ with
$C=2+2\log\bigl(2/(g\lambda_0^N)\bigr)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:intrinsic-law}]
Theorem~\ref{thm:universal-upper} gives the upper bounds. Let
$P=\sum_aT_a$ with stationary row $\pi$. For each $T_a$ let $\ell_a$
and $r_a$ be its positive left and right eigenvectors, with
$\ell_a\mathbf1=1$, and let $\rho_a$ be the corresponding eigenvalue.

\emph{The iid case.}
If all $\ell_a$ coincide, positivity of $P$ forces their common value
to be $\pi$ and $\sum_a\rho_a=1$. Then for every word $a_1\cdots a_L$,
$\pi T_{a_1}\cdots T_{a_L}\mathbf1=\prod_j\rho_{a_j}$, so the output
is iid. If all $r_a$ coincide, their common direction is $\mathbf1$,
the unique positive right eigenvector of the stochastic matrix $P$.
Thus $T_a\mathbf1=\rho_a\mathbf1$, which gives the same product
formula. Conversely, suppose the output is iid. The probability of
the next symbol $a$ is an affine function $s_a+t_ax_H$ of the
posterior contrast $x_H$. If every $t_a$ vanishes, all $T_a$ have
right eigenvector $\mathbf1$. Otherwise the constant conditional
probability of a symbol with $t_a\ne0$ forces $x_H$ to be constant
almost surely. Its mean is the contrast of $\pi$. The update identity
then gives $\pi T_a=\Pr(X_0=a)\pi$ for every $a$, because every symbol
has positive probability. This proves the eigenvector criterion. An
iid future is generated exactly with one state.

\emph{The lower bound.}
Assume the output is not iid. Then $\rho_S=2$, and by the criterion
neither all $\ell_a$ nor all $r_a$ coincide. Let $r=r_D$ and let
$k\ge1$ be least with $q=2^k>r$, so that $q\le2r$.
Lemma~\ref{lem:line-nodes} gives $q$-point sets with
$s\ge e^{-Cq}$. Theorem~\ref{thm:nodes} gives risk at least
$c_S(e^{-Cq}/q)^{\kappa_S}\ge e^{-C_Sr}$ for every device, which is
the lower bound in \eqref{eq:intrinsic-classical}. The orders of the
minimum sizes follow.
\end{proof}

\section{Sharp bounds for larger sources}\label{sec:thick}

A source has \emph{thick posterior sets} if $\Omega_\to$ has nonempty
interior relative to $\Delta$ and $\Omega_\leftarrow$ has nonempty
interior relative to $\Delta^{*}$.

\begin{theorem}\label{thm:open-class}
Let $S$ have $n\ge2$ hidden states, strictly positive invertible
symbol matrices, and thick posterior sets. Then $\rho_S=n$, and there
is $C_S>0$ such that, for every $D\ge1$ and
$\diamond\in\{\mathrm{cl},\mathrm q\}$,
\[
 G_D^\diamond(S)\ge e^{-C_Sr_D^{1/(n-1)}} .
\]
With Theorem~\ref{thm:universal-upper}, the minimum classical state
count is $\Theta(L_\varepsilon^{\,n-1})$ and the minimum quantum
dimension is $\Theta(L_\varepsilon^{\,(n-1)/2})$ as
$\varepsilon\downarrow0$, where $L_\varepsilon=\log(1/\varepsilon)$.
\end{theorem}

The proof places a product grid inside both sets, in coordinates where
the reciprocal matrix becomes an explicit kernel.

\begin{lemma}[A grid kernel]\label{lem:grid-kernel}
Let $m\ge1$, $0<\varrho\le(2m)^{-1/2}$ and $q\ge2$. Put
$t_s=\varrho s/q$ for $1\le s\le q$, let
$\Gamma_q=\{t_1,\dots,t_q\}^m$ with $M=q^m$ points $\gamma_i$, and
\[
 \mathsf H_{ij}=\frac1{1-\gamma_i\cdot\gamma_j},\qquad
 \gamma\cdot\gamma'=\sum_{l=1}^m\gamma_l\gamma'_l .
\]
Then $\mathsf H$ is symmetric positive definite and
\begin{equation}\label{eq:grid-kernel-bound}
 \lambda_{\min}(\mathsf H)\ge
 q^{-2m}\Bigl(\frac{\varrho}{8e}\Bigr)^{2m(q-1)} .
\end{equation}
\end{lemma}
\begin{proof}
Since $0\le\gamma_i\cdot\gamma_j\le m\varrho^2\le1/2$, the geometric
and multinomial expansions converge absolutely:
\[
 \mathsf H_{ij}=\sum_{\nu\in\mathbb N_0^m}
   \frac{|\nu|!}{\prod_l\nu_l!}\,\gamma_i^\nu\gamma_j^\nu .
\]
Every weight is at least one, and every term is a positive
semidefinite matrix of rank one. Keeping $0\le\nu_l<q$ gives
$\mathsf H\succeq V_mV_m^{\mathsf T}$, where $V_m=V^{\otimes m}$ and
$V_{sj}=t_s^{\,j-1}$ for $1\le s,j\le q$.

The columns of $V^{-1}$ are the coefficient vectors of the Lagrange
polynomials of the nodes. For fixed $s$,
\[
 \prod_{l\ne s}|t_s-t_l|
 =\Bigl(\frac\varrho q\Bigr)^{q-1}(s-1)!\,(q-s)!
 \ge\Bigl(\frac\varrho q\Bigr)^{q-1}\frac{(q-1)!}{2^{q-1}}
 \ge\Bigl(\frac{\varrho}{4e}\Bigr)^{q-1},
\]
by $\binom{q-1}{s-1}\le2^{q-1}$, $(q-1)!\ge((q-1)/e)^{q-1}$ and
$(q-1)/q\ge1/2$. The coefficients of $\prod_{l\ne s}(x-t_l)$ have
absolute sum at most $\prod_{l\ne s}(1+t_l)\le2^{q-1}$. Each column of
$V^{-1}$ thus has $\ell^1$ norm at most $(8e/\varrho)^{q-1}$, and
$\|V^{-1}\|_2\le q(8e/\varrho)^{q-1}$. Hence
$\sigma_{\min}(V_m)=\sigma_{\min}(V)^m
 \ge q^{-m}(\varrho/8e)^{m(q-1)}$, and
$\lambda_{\min}(\mathsf H)\ge\sigma_{\min}(V_m)^2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:open-class}]
Put $m=n-1$.

\emph{Rank.}
Every point of $\Omega_\leftarrow$ is a limit of normalized columns
$T_v\mathbf1$, by \eqref{eq:open-contraction}. The span of these
columns is a subspace containing a relatively open subset of
$\Delta^{*}$, so it is $\mathbb R^n$. In the same way the rows
$\pi T_u$ span $\mathbb R^n$. The word-probability matrix is the
product of these two families, so $\rho_S=n$.

\emph{Coordinates.}
Fix $p^{*}$ in the relative interior of $\Omega_\to$ and a column
$h^{*}$ whose normalization lies in the relative interior of
$\Omega_\leftarrow$, scaled so that $\langle p^{*},h^{*}\rangle=1$.
Both are strictly positive. Put $h^{*}_{\max}=\max_ih^{*}_i$. For
$p\in\Delta$ and nonzero nonnegative columns $h$ define
\[
 \varphi(p)=p^{*}-\frac{p}{\langle p,h^{*}\rangle},\qquad
 \psi(h)=\frac{h}{\langle p^{*},h\rangle}-h^{*} .
\]
Then $\langle\varphi(p),h^{*}\rangle=0$ and
$\langle p^{*},\psi(h)\rangle=0$. Expanding
$\langle p^{*}-\varphi(p),h^{*}+\psi(h)\rangle$ gives
\begin{equation}\label{eq:open-pairing}
 \langle p,h\rangle=\langle p,h^{*}\rangle\,\langle p^{*},h\rangle\,
 \bigl(1-\langle\varphi(p),\psi(h)\rangle\bigr).
\end{equation}
The pairing between the rows annihilating $h^{*}$ and the columns
annihilated by $p^{*}$ is nondegenerate: such a row orthogonal to all
such columns is a multiple of $p^{*}$, and
$\langle p^{*},h^{*}\rangle\ne0$. Choose dual bases of these two
$m$-dimensional spaces, so that
$\langle y,\zeta\rangle=\sum_{l=1}^my_l\zeta_l$ in coordinates. The
map $p\mapsto p/\langle p,h^{*}\rangle$ is a homeomorphism of $\Delta$
onto the simplex $\{x\ge0:\langle x,h^{*}\rangle=1\}$. Hence $\varphi$
maps a neighbourhood of $p^{*}$ in $\Delta$ onto a neighbourhood of
zero, and likewise $\psi$ on $\Delta^{*}$. Choose
$\varrho\in(0,(2m)^{-1/2}]$ such that every $y$ with all
$|y_l|\le\varrho$ lies in $\varphi(\Omega_\to)$ and every $\zeta$ with
all $|\zeta_l|\le\varrho$ lies in $\psi(\Omega_\leftarrow)$.

\emph{Test points.}
Let $r=r_D$ and let $q\ge2$ be the least integer with $q^m>r$, so
that $q\le3r^{1/m}$. For each node $\gamma_i$ of the grid $\Gamma_q$
let $p_i\in\Omega_\to$ have coordinates $\varphi(p_i)=\gamma_i$, and
let $h_j\in\Omega_\leftarrow$ have coordinates $\psi(h_j)=\gamma_j$.
By \eqref{eq:open-pairing},
\[
 \frac1{\langle p_i,h_j\rangle}=a_ib_j\mathsf H_{ij},\qquad
 a_i=\frac1{\langle p_i,h^{*}\rangle}\ge\frac1{h^{*}_{\max}},\qquad
 b_j=\frac1{\langle p^{*},h_j\rangle}\ge1 .
\]
Hence the reciprocal matrix of these $M=q^m$ points has least
singular value at least
$s=\lambda_{\min}(\mathsf H)/h^{*}_{\max}$. By
\eqref{eq:grid-kernel-bound}, $s/M\ge e^{-c_1q}$ for a constant $c_1$
of the source. Theorem~\ref{thm:nodes} gives risk at least
$c_Se^{-\kappa_Sc_1q}\ge e^{-C_Sr^{1/m}}$ for every device.
The orders of the minimum sizes follow from this bound and
Theorem~\ref{thm:universal-upper}.
\end{proof}

A covering condition implies the hypothesis and survives small
perturbations.

\begin{proposition}\label{prop:open-covering}
Let $V\subset\Delta$ be compact with nonempty relative interior.
\begin{enumerate}
\item If $V\subset\bigcup_a\mathcal F_a(V)$, then $V\subset\Omega_\to$.
 Likewise $V\subset\bigcup_a\mathcal F^{*}_a(V)$ for
 $V\subset\Delta^{*}$ gives $V\subset\Omega_\leftarrow$.
\item Let every $T_a$ be invertible, let $V$ lie in the relative
 interior of $\Delta$, and let
 $V\subset\bigcup_a\mathcal F_a(\operatorname{int}V)$. Then this
 inclusion holds for all tuples of matrices sufficiently close to
 $(T_a)_a$. The same is true for the maps $\mathcal F^{*}_a$.
\end{enumerate}
\end{proposition}
\begin{proof}
\emph{1.} Let $y\in V$. Choose $a_1$ and $y_1\in V$ with
$y=\mathcal F_{a_1}(y_1)$, then $a_2$ and $y_2\in V$ with
$y_1=\mathcal F_{a_2}(y_2)$, and so on. For each $k$,
$y=\mathcal F_{a_k\cdots a_1}(y_k)$ lies in $\mathcal F_w(\Delta)$
for a word of length $k$. Hence $y\in\Omega_\to$. For the maps
$\mathcal F^{*}_a$ the same choice gives
$y=\mathcal F^{*}_{a_1\cdots a_k}(y_k)$.

\emph{2.} For invertible $T_a$, the map $\mathcal F_a$ is the
restriction of a projective transformation, with inverse
$y\mapsto yT_a^{-1}/(yT_a^{-1}\mathbf1)$ on its image. The sets
$O_a=\mathcal F_a(\operatorname{int}V)$ are relatively open and cover
the compact set $V$. Choose compact $V_a\subset O_a$ with
$V=\bigcup_aV_a$. Each $\mathcal F_a^{-1}(V_a)$ is a compact subset
of $\operatorname{int}V$. The inverse map depends continuously on the
matrix, uniformly on $V_a$. For matrices close enough to $T_a$ the
perturbed inverse is therefore defined on $V_a$ and maps it into
$\operatorname{int}V$. Then $V_a$ lies in the perturbed image of
$\operatorname{int}V$, and the covering persists. The argument for
$\mathcal F^{*}_a$ is identical.
\end{proof}

\begin{proposition}\label{prop:open-example}
Fix $n\ge2$ and $c,\epsilon>0$ with $\epsilon(1+c)(n+c)\le1/(2n)$.
For $1\le a\le n$ let $s_a=\mathbf1^{\mathsf T}+ce_a$ and
\[
 T_a=\omega\bigl(I+\epsilon\,s_a^{\mathsf T}s_a\bigr),\qquad
 \omega=\frac1{n+\epsilon(n+c)^2}.
\]
These $n$ symmetric matrices are strictly positive and invertible, and
their sum is doubly stochastic. The resulting source with $n$ hidden
states and $n$ symbols satisfies the strict covering condition of
Proposition~\ref{prop:open-covering}(2) in both directions.
\end{proposition}
\begin{proof}
The diagonal entries of $T_a$ are $\omega(1+\epsilon s_a(i)^2)$ and
the others are $\omega\epsilon s_a(i)s_a(j)\ge\omega\epsilon$. Also
$\det T_a=\omega^n(1+\epsilon\|s_a\|_2^2)>0$. Since
$\sum_as_a=(n+c)\mathbf1^{\mathsf T}$ and $s_a\mathbf1=n+c$,
\[
 \sum_aT_a\mathbf1=\omega\bigl(n+\epsilon(n+c)^2\bigr)\mathbf1
 =\mathbf1,
\]
and the sum is symmetric.

For $p\in\Delta$ we have
$pT_a=\omega(p+\epsilon\,(ps_a^{\mathsf T})\,s_a)$. With
$\hat s_a=s_a/(n+c)\in\Delta$ and $x_a(p)=\epsilon(n+c)\,ps_a^{\mathsf T}$,
\[
 \mathcal F_a(p)=(1-\tau_a(p))\,p+\tau_a(p)\,\hat s_a,\qquad
 \tau_a(p)=\frac{x_a(p)}{1+x_a(p)}\in\Bigl(0,\frac1{2n}\Bigr],
\]
because $ps_a^{\mathsf T}\le1+c$. Thus $\mathcal F_a$ moves each point
toward $\hat s_a$ along a segment.

The points $\hat s_1,\dots,\hat s_n$ are affinely independent. Write
points of their convex hull as $\sum_a\lambda_a\hat s_a$ and let
\[
 V=\Bigl\{\sum_a\lambda_a\hat s_a:\ \lambda_a\ge\frac1{4n},\
 \sum_a\lambda_a=1\Bigr\}.
\]
This set is compact, has nonempty relative interior and lies in the
interior of $\Delta$. Let $y\in V$ and choose $a$ with
$\lambda_a\ge1/n$. For $t\ge1$ put $y(t)=\hat s_a+t(y-\hat s_a)$. Its
coefficients are $t\lambda_b$ for $b\ne a$ and $1-t(1-\lambda_a)$.
Let $t_{\max}=(1-\tfrac1{2n})^{-1}$. For $1<t\le t_{\max}$,
\[
 t\lambda_b>\lambda_b\ge\frac1{4n},\qquad
 1-t(1-\lambda_a)\ge1-\frac{1-1/n}{1-1/(2n)}
 =\frac1{2n-1}>\frac1{4n},
\]
so $y(t)\in\operatorname{int}V$. The function
$\chi(t)=(1-\tau_a(y(t)))\,t$ is continuous on $[1,t_{\max}]$, with
$\chi(1)<1$ and $\chi(t_{\max})\ge(1-\tfrac1{2n})t_{\max}=1$. Choose
$t^{*}\in(1,t_{\max}]$ with $\chi(t^{*})=1$. Then
$\mathcal F_a(y(t^{*}))=\hat s_a+\chi(t^{*})(y-\hat s_a)=y$. Hence
$V\subset\bigcup_a\mathcal F_a(\operatorname{int}V)$.

Since $T_a$ is symmetric,
$\mathcal F_a^{*}(h)=\mathcal F_a(h^{\mathsf T})^{\mathsf T}$. The
transposed set therefore satisfies the same strict covering for the
maps $\mathcal F^{*}_a$.
\end{proof}

\begin{corollary}\label{cor:open-class}
For every $n\ge2$ there is a nonempty open set of $n$-state sources
with $n$ symbols for which the error orders of
Theorem~\ref{thm:universal-upper} are attained, with matching lower
bounds for all admitted devices.
\end{corollary}
\begin{proof}
The two propositions give a nonempty open set of sources with
positive invertible matrices and thick posterior sets; positivity and
invertibility are open conditions. Theorem~\ref{thm:open-class}
applies to each of them.
\end{proof}

\section{Sharing a register across streams}\label{sec:joint-proof}

Buying a separate device for each stream requires enough memory in
each to meet a share of the error budget. A shared device can assign
a large register to a stream only rarely. We make the choice using
private randomness, independently of the observations. The rare
choices carry the high powers of the posterior. They contribute to
the generated law because the averaging in~\eqref{eq:risk} precedes
the logarithm.

\subsection{A lower bound for arbitrary joint devices}

\begin{proof}[Proof of the lower bound in Theorem~\ref{thm:shared}]
The iid case is immediate. In the other cases the one-stream tests
of Lemma~\ref{lem:line-nodes} or Theorem~\ref{thm:open-class}
give $M=q^m$ points on each side with least singular value
$s\ge e^{-Cq}$ for every power of two $q\ge2$. Here and below
constants may depend on $S$ only. Use the words in the proof
of Theorem~\ref{thm:nodes}. Their lengths satisfy $\ell=O(q)$.
Uniformly in the earlier past the true table $X$, with rows $u_i$
and columns $(v_j,w_\iota)$, obeys
\[
 \sigma_M(X)\ge\frac{\sigma_{\min}(Z)}{\|\mathsf A\|_2}
             \ge e^{-C'q}.
\]
Indeed $X\mathsf A=Z$, so this follows by testing every unit row
on the left. Each observed pair $u_iv_j$ has conditional probability
at least $e^{-C'q}$ after increasing $C'$.

Use all tuples of the selected words. Given the earlier joint past,
the true table is the tensor product of the $k$ individual tables,
up to row and column permutations. Its least row singular value
is at least $e^{-C'kq}$, and each tuple of observed pairs has
probability at least $e^{-C'kq}$. Lemma~\ref{lem:forecast-rank}
continues to bound the rank of \emph{any} joint device by $r_D$.
If $r_D<q^{km}$, a unit left null vector for its table therefore
gives
\begin{equation}\label{eq:joint-rank-test}
                         \mathcal R\ge e^{-C'' kq}.
\end{equation}
When $L_\varepsilon/k$ is large, choose the largest power of two
$q\le L_\varepsilon/(2C'' k)$. The risk bound forces
$D^{a_\diamond}\ge q^{km}$. Taking logarithms gives the desired
lower bound. For bounded $L_\varepsilon/k$ enlarge $C_S$ and
use $B_\diamond\ge0$.
\end{proof}

\subsection{A memory with a random choice of degree}

We first change the implementation of the one-stream construction
in Section~\ref{sec:universal}. Its block labels $(u,w)$ and
alignment are unchanged. Assume $m\ge1$. Take an integer $B\ge k$
and let $\mathcal J=\{1,2,4,\ldots,J_*\}$ consist of powers of two up
to $B$, with $J_*$ the largest. Set $K=2J_*-1\ge B$.
Group the stored monomials by degree and put
\[
 I_j=\{\alpha:j\le|\alpha|<2j\},\qquad
 w_j=\frac{2^{-j}}{\sum_{l\in\mathcal J}2^{-l}}\quad(j\in\mathcal J).
\]
The register for group $j$ needs size $d_j\le C j^{m/a_\diamond}$,
choosing the smallest power of two with $d_j^{a_\diamond}-1\ge|I_j|$.
Use a disjoint union of classical labels or an orthogonal direct sum
of quantum registers, so the space for the group index is counted.
At a block update, read the old group $i$ and choose the next group
$j$ with probability $w_j$. On an input with Walsh or Pauli means
$r_\nu$ in group $i$, produce the means
\begin{equation}\label{eq:group-transition}
 r'_\alpha=\frac{1}{w_j}
      \left(\mathsf u_\alpha+\sum_{\nu\in I_i}
                     \mathsf M_{\alpha\nu}r_\nu\right),\qquad
 \alpha\in I_j .
\end{equation}
The coefficients are exactly those of Step~4 in Section~\ref{sec:universal}.
The division is paid for by the small coefficient bound.
With $q_0\le1/14$ from~\eqref{eq:general-small-coefficients}, the sum
of absolute constant and linear coefficients for this transition
is at most
\[
 w_j^{-1}\sum_{l=j}^{2j-1}q_0^l
       \le \frac{(2q_0)^j}{1-q_0}\le\frac{2}{13}<\frac13 .
\]
Here $q_i=\|G_{uv,i}\|_{\mathrm A}$ for the coordinate maps, as
in Step~4. The degree-$l$ bound follows by summing $\prod_i q_i^{\alpha_i}$
and using the multinomial theorem. The construction of
Lemma~\ref{lem:affine-physical} works also between different
dimensions. Measure the input signs and prepare the output signs
in the respective bases, with all unused features zero. Every
transition contains a common uniform preparation on the destination
of weight at least $2/3$.

For a fixed observed past and alignment, let
$\widehat z_\nu=w_i\E[r_\nu\mid i]$ for $\nu\in I_i$.
Averaging~\eqref{eq:group-transition} over $i$ and weighting by
$w_j$ recovers precisely
$\widehat z'=\mathsf u+\mathsf M\widehat z$.
At the cut, use the measurement of Step~6 restricted to the
active group, with no division by $w_i$. Its average is the full
truncated readout, and each outcome has probability at least
$\mu/2$ on every input. The single-stream readout error in
$\ell^1$ is thus $O(4^{-K})$ by the same recursion. Uniform
boundedness for the recursion follows already from finiteness of
$K$, since every sign mean is in $[-1,1]$.

\subsection{Charging for the total size}

\begin{proof}[Proof of the upper bound in Theorem~\ref{thm:shared}]
If $m=0$, one label suffices. Otherwise align the $k$ streams using
one common uniform position as in~\eqref{eq:counted-phase-tags}.
As a reference, take independent group choices across streams
conditional on that position. The actual memory allows only tuples
\[
 \mathcal T_B=\{(j_1,\ldots,j_k)\in\mathcal J^k:
                              j_1+\cdots+j_k\le B\}.
\]
At each block update draw the new tuple from the product law
conditioned on $\mathcal T_B$, independently of the old tuple.
Apply the product of the transitions~\eqref{eq:group-transition}.
This is a fixed channel for each incoming symbol tuple, including
the buffer operations of Step~5. Reading the orthogonal labels
first defines it on arbitrary quantum inputs. The conditional
distribution is part of the fixed program.

\emph{Accumulated error.}
The discarded probability $\delta_B$ of the reference draw satisfies
$\delta_B\le C^k2^{-B/2}$ by the exponential moment
$\sum_j w_j 2^{j/2}\le2\sum_{j\ge1}2^{-j/2}$.
Fix the past and the alignment, so the block labels are fixed.
Both update rules have an input-independent preparation component
of weight $\eta=(2/3)^k$, obtained by taking the uniform preparation
in every coordinate. For each rule the destination tuple law is
independent of the input. Thus each contracts trace-norm or classical
$\ell^1$ differences by at most $1-\eta$ on the group registers.
This also gives stationary causal memories by
Lemma~\ref{lem:stationary-memory}, mixing the alignments exactly
as in Step~5. No product assumption on the actual memory is needed.

Embed the allowed registers in the reference space. On any allowed
input the two outputs differ by at most $2\delta_B$ in norm, since
only the distribution of destination tuples changes. Comparing
successive block ends from the remote past therefore costs at most
$2\delta_B/\eta$ in total, including after measurement.
In the reference process the registers factor at a fixed alignment:
start with a product and take the unique remote-past limit.
The product of the $k$ representative priors $p'_J$ of Step~6
induces the true joint future law. The actual readout differs from that
product by at most $C k4^{-K}+2\delta_B/\eta$ in $\ell^1$ by a
telescoping product bound. Every joint readout probability is at
least $(\mu/2)^k$, since the product measurement has that operator
lower bound. Run the exact product source on the same memory.
Lemma~\ref{lem:hidden-kl} and convexity over alignments give
\[
 \mathcal R\le (2/\mu)^k(C k4^{-K}+2\delta_B/\eta)^2
                  \le \exp(C_1 k-c_1 B).
\]
Indeed $K\ge B$ and $2\delta_B/\eta\le
2(3C/2)^k 2^{-B/2}$. Thus the exponential cost in $k$ from
contraction and the readout floor is absorbed by a linear choice
of $B$. For instance, take $B=\lceil C_2(k+L_\varepsilon)\rceil$
with $c_1 C_2\ge \max(C_1,1)$ and $C_2$ large enough for the
construction above.

\emph{Dimension.}
Including all block labels costs at most
$H_S^k\sum_{\mathcal T_B}\prod_{l=1}^k d_{j_l}$ states or dimensions.
This space already accommodates the $n^k$ generation labels because
$H_S\ge n$. Put $t=k/B\le1$ and $p=m/a_\diamond>0$. The cost is at most
\[
 (CH_S)^k e^{tB}
       \left(\sum_{j=1,2,4,\ldots}j^p e^{-tj}\right)^k
 \le \bigl[C_3(B/k)^p\bigr]^k .
\]
Below $1/t$ the sum is bounded by a geometric series, and above
$1/t$ the exponential gives the same $O_p(t^{-p})$ bound by
successive doubling. Taking base-two logarithms proves~\eqref{eq:shared}.
\end{proof}

\subsection{How many streams must share a register?}

Partition the $k$ streams into groups of at most $b$ and give
each group its own device. Groups use independent private randomness,
with no shared state, communication or entanglement. Within a group
there is no restriction on joint processing. Minimize the sum of
the logarithms of the dimensions over partitions and devices at
total risk at most $\varepsilon$. Denote this minimum by
$B_\diamond^{(\le b)}(k,\varepsilon)$.

\begin{corollary}[Group size]\label{cor:group}
For the sources with matching bounds in Theorem~\ref{thm:shared},
uniformly for $1\le b\le k$ and $0<\varepsilon\le1$,
\[
 B_\diamond^{(\le b)}(k,\varepsilon)=
 \frac{km}{a_\diamond}\log_2\!\left(1+
    \frac{\log(k/(b\varepsilon))}{b}\right)+O_S(k).
\]
For a fixed positive total tolerance and dependent observations,
storage per stream stays bounded exactly when $b=\Omega(\log k)$.
\end{corollary}
\begin{proof}
For group sizes $s_i$ the risks $\epsilon_i$ add, by independence.
For $m>0$ they are strictly positive by~\eqref{eq:joint-rank-test}.
Put $f_b(x)=\log_2(1+\log(1/x)/b)$. On $(0,1]$ this function
is decreasing and convex, since the sign of its second derivative
is that of $b+\log(1/x)-1$. Applying the lower bound to each
group and using Jensen's inequality gives
\[
 \sum_i s_i f_{s_i}(\epsilon_i)\ge
 k f_b\left(\sum_i s_i\epsilon_i/k\right)
 \ge k f_b(b\varepsilon/k).
\]
For the upper bound use $\lceil k/b\rceil$ groups, all of size $b$
except possibly the last, with equal tolerances. Rounding the
group count adds at most $\log 2$ inside the numerator of the
fraction. The last group of size $r<b$ costs at most an extra
$(m/a_\diamond)r\log_2(b/r)=O_S(k)$. The iid case is immediate.
The same boundedness threshold holds for fixed $\varepsilon>1$.
Use tolerance one for the upper bound. For necessity, if
$b=o(\log k)$ on a subsequence, groups of risk above one account
for at most $b\varepsilon=o(k)$ streams. Apply the same Jensen
bound to the others, whose total risk is at most $\varepsilon$.
\end{proof}

\subsection{What if observation is deterministic?}

Suppose the state at the cut must be a deterministic label of
the observed past. Generation may still be randomized. The following
comparison separates the effect of observation randomness from
the benefit of pooling.

\begin{proposition}[Deterministic observation]\label{prop:deterministic}
For any strictly positive source with invertible symbol matrices
and dependent observations, the least number of bits under this
restriction is
\[
                       \Theta_S\bigl(k\log(k/\varepsilon)\bigr)
              \qquad (k/\varepsilon\to\infty).
\]
The lower bound allows any joint summary and any continuation
law per label. The upper bound uses deterministic symbol updates
and generates on the same memory.
\end{proposition}
\begin{proof}
Keep the last $l$ symbols on each stream. Uniform contraction
\eqref{eq:open-contraction} and the positive lower bound on hidden
probabilities give total risk $O_S(k\theta^{2l})$ by
Lemma~\ref{lem:hidden-kl}. Choose $l=O_S(\log(k/\varepsilon))$
large enough to meet the tolerance and to hold the $n^k$ generation
labels after the cut.

For the converse choose a basis consisting of columns $T_v\mathbf1$
for their span over all words, starting with $\mathbf1$. Write $x(p)$ for
the vector of probabilities of the selected words under prior $p$.
The vector determines the future law. Each $T_a$ restricts to an
invertible map of this span, so updating $x$ multiplies by an
invertible matrix and normalizes the constant coordinate to one.
Its inverse on the image is Lipschitz, since the normalizing
denominator there is bounded away from zero. Thus each update
preserves at least a fraction $\lambda\in(0,1)$ of distances in
the maximum norm.

The random vector $X=x(p_H)$ is nonconstant, since otherwise past
and future would be independent. Two suffixes of some common
length $N$ therefore send the entire simplex into sets of $x$-values
separated by a gap $g>0$, by uniform contraction. Conditional on
any more recent suffix, either specified block has probability at
least $\delta>0$ by positivity of the reversed matrices
$\operatorname{diag}(\pi)^{-1}T_a^{\mathsf T}\operatorname{diag}(\pi)$.
Expose the past in blocks from newest to oldest. After $j$ blocks,
a ball of radius $t$ can meet at most one of the two possible
images whenever $2t<g\lambda^{Nj}$. At each such step at least
$\delta$ of the conditional mass is excluded. Iteration gives
\[
           \sup_y\Pr(\|X-y\|_\infty\le t)\le C t^\alpha
                      \quad (0<t\le1)
\]
for some $\alpha>0$.

Let $H_i,F_i$ be the past and future of stream $i$, and $U$ the
joint label. The chain rule and independence of the streams give
\[
 \sum_i I(H_i;F_i\mid U,H_{<i})\le I(H_{1:k};F_{1:k}\mid U)
 \le\varepsilon,\qquad
 \sum_i I(H_i;U,H_{<i})\le\log D .
\]
For the first inequality, expand the joint information in the pasts
$H_i$ one at a time, then retain only $F_i$ from the joint future
in each term. The best forecast given $U$ is its true conditional
law, so the joint information is at most the risk. The sum on the
right is $I(H_{1:k};U)$ by independence. For a uniform independent index $J$, use
the conditional word probabilities given $(J,U,H_{<J})$ as an
estimate $\widehat X$ of $X_J$. Given also $H_J$ these probabilities
are $X_J$, by independence. Pinsker's inequality and data processing
now give
\[
 \E\|X_J-\widehat X\|_\infty^2\le\varepsilon/(2k),\qquad
 I(X_J;\widehat X)\le(\log D)/k .
\]
The event of error at most $t=\sqrt{\varepsilon/k}$ has probability
at least $1/2$ under the joint law and at most $Ct^\alpha$ under
the product of its marginals. Applying relative entropy to this
binary event gives $I(X_J;\widehat X)\ge
\tfrac12\log(1/(Ct^\alpha))-\log 2$ for small $t$, as required.
\end{proof}

\section{Discussion}\label{sec:discussion}

Two savings come from different features of the task. At high
precision, a quantum register can carry more linearly independent
functions of the past than a classical register of the same size.
Measurement and state preparation at the block updates suffice to
attain the leading storage bound. For many streams, both kinds of
device can share the cost of rarely needed high degrees. The proof
charges for every permitted combination of group labels, even though
only one combination is used in each run.

Theorem~\ref{thm:fixed} determines both leading constants at fixed
total error on an open family. The proof uses weak dependence twice.
It allows a quantum generator for pairs of signals and it keeps the
number of labels small while reading. Which sources outside that
neighbourhood allow these two steps? A second question concerns sources whose reachable distributions
occupy only a small part of the simplex. The
\hyperref[sup:start]{Supplemental Material}~\cite{SuppMat}
gives a three-state example on a curve and a singular two-state
example with a different optimal rate. The results here concern
persistent memory. The description of the known transition rules,
numerical precision and running time are separate costs.
\else
\section*{Scope}
The proof gives a family of sources with optimal costs at fixed
total tolerance. It leaves open how far this family extends and
how many dimensions an odd number of streams requires for nonsquare
$n$. We count the maximum storage retained between steps. The cost
of learning the source, specifying real numbers and executing each
update is outside this model.
\fi
\section*{AI Use Disclosure}
OpenAI Codex developed arguments, drafted and revised the text,
compared references and ran numerical checks. Earlier drafts also
used Anthropic Claude. The computational checks concern finite
examples and do not certify the proofs.

\section*{Data Availability}
The examples are specified in the text. The accompanying script
\texttt{check\_fixed.py} tests the explicit construction without
external data. For Theorem~\ref{thm:twocost},
\texttt{check\_two.py} checks the scalar estimates at $t=1/200$
by rational arithmetic. After scaling, the upper estimates increase
with $t$, or follow from $1-t\le1-1.02t^2$. The sign enumeration
checks only the limiting coefficient.
\iflongversion
\appendix
\section{Implementation lemmas}\label{app:implementation}
The three lemmas below implement the construction in
Sections~\ref{sec:universal} and~\ref{sec:joint-proof}. They define the memory from the observed
past, realize the approximate updates by valid stochastic maps and
quantum channels, and bound the error in the generated future.
\subsection{Constructing stationary memories}\label{sec:stationary}

A device in our model has no starting time. The next lemma shows how
to define such a device from update rules: it constructs the memory
at every time from the remote past. It is used only to build the
devices of the upper bounds, and places no restriction on the devices
covered by the lower bounds. In the lemma the update applied at time
$t$ may depend on the observed past; in each application we check
separately that the current symbol and the stored memory determine
it.

\begin{lemma}[Memories defined from the remote past]\label{lem:stationary-memory}
Let $(X_t)_{t\in\mathbb Z}$ be stationary. Suppose a finite-dimensional
sequence of local maps is measurable from $X_{\le t}$ and is
shift-covariant: moving the input sequence by one time unit moves
the sequence of maps by the same unit.
\begin{enumerate}
\item For classical kernels $\mathsf K_t$, suppose a fixed probability
row $\nu$ and $\eta>0$ satisfy $\mathsf K_t(i,j)\ge\eta\nu_j$
for all $t,i,j$. There is an actual jointly stationary causal label
process with these conditional transitions, using fresh private coins
independent of the entire source. Its conditional mean rows satisfy
$z_t=z_{t-1}\mathsf K_t$.
\item For CPTP maps $\mathcal K_t$, suppose
$\|\mathcal K_t(\rho-\sigma)\|_1\le q\|\rho-\sigma\|_1$ for
all density matrices and a fixed $0\le q<1$. Composing from the remote past
gives a unique past-measurable stationary density matrix
$\sigma_t=\mathcal K_t(\sigma_{t-1})$, independent of the starting state.
\end{enumerate}
\end{lemma}
\begin{proof}
For the first assertion, if $\eta=1$ prepare $\nu$ at each step.
Otherwise write
$\mathsf K_t=\eta\mathbf1\nu+(1-\eta)\widetilde{\mathsf K}_t$.
At every time take an independent Bernoulli coin of parameter $\eta$,
a fresh sample from $\nu$, and a uniform variable for sampling a row
of $\widetilde{\mathsf K}_t$. All these variables are independent of
the entire source. A successful coin replaces the label by its fresh
sample; otherwise the old label is updated with
$\widetilde{\mathsf K}_t$. This realizes exactly $\mathsf K_t$.

Among the last $k$ times, the probability of no replacement is
$(1-\eta)^k$. Thus a most recent replacement before any prescribed
$t$ exists almost surely. Start there and apply the finitely many
subsequent updates. This defines the label simultaneously for every
integer $t$, by a countable intersection of probability-one events.
All earlier initial labels give the same result once a replacement
has occurred. The replacement time is used to define the process,
not retained by the online device.

The label up to time $t$ is a function of the observed past and private
variables up to $t$. Its conditional transitions are the stated kernels,
since the next coins are fresh. Given the observed past, these private
variables are independent of future source symbols, proving
\eqref{eq:nonanticipating} and the mean-row recursion. The construction
commutes with time shifts; the source and independent coin sequences
have stationary joint law. This proves joint stationarity.

For the second assertion, let $\sigma_t^{[k]}$ be the result of the
last $k$ maps applied to any starting density matrix. If the start is
moved farther back, the common last $k$ maps give
\[
 \|\sigma_t^{[k]}-\sigma_t^{[\ell]}\|_1\le2q^k,
 \qquad \ell\ge k.
\]
The sequence is uniformly Cauchy. Its limit is a density matrix,
is independent of the start, and is measurable from the past as a
limit of measurable finite compositions. Continuity gives the update
identity; shift covariance of the compositions passes to the limit
and proves stationarity. No quantum reference or private state outside
the local register is used.
\end{proof}

The lemma also applies when updates occur only at the ends of blocks
of a fixed length: apply it to the process observed at those times,
for each alignment of the blocks, and then choose the alignment
uniformly at random. It does not assert contraction of a register
that also stores the position inside a block, since different
positions never merge.
\subsection{Implementing affine updates}

To retain functions $r_j(x)$ of an unknown posterior, the device must
update their means from the observed symbols alone. We implement affine
updates of the form
\begin{equation}\label{eq:affine-moments}
 r\longmapsto b+\mathsf M r,\qquad
 a_0:=\sum_j|b_j|,\quad a_1:=\sum_{j,\ell}|\mathsf M_{j\ell}|,\quad a_0+a_1<1.
\end{equation}
For a power-of-two dimension $d$, use the $M=d^2-1$ nonidentity Hermitian Pauli strings
$P_j$ (tensor products of $I,X,Y,Z$), with $P_1$ acting as $Z$ on the first qubit and trivially on the others when $d>1$.
They have eigenvalues $\pm1$ and
$\tr(P_jP_\ell)=d\,\mathbf1_{j=\ell}$. If $\sum_j|r_j(x)|\le1$,
then $\rho_x=(I+\sum_jr_j(x)P_j)/d$ is a density matrix with
$\tr(P_j\rho_x)=r_j(x)$.

\begin{lemma}\label{lem:affine-physical}
The affine update \eqref{eq:affine-moments} is realized by a CPTP map
on all $d$-dimensional inputs. On trace-zero differences it contracts
trace norm by at most $a_1$. For every power of two $N$, the same coordinate
update with $M=N-1$ is realized by an $N$-state stochastic map; its
mean-feature errors contract in coefficient $\ell^1$ norm by at most $a_1$.
\end{lemma}
\begin{proof}
On unnormalized inputs $X$, let
\[
 \begin{aligned}
 \mathcal D_0(X)&=\tr(X)I/d,&
 \mathcal P_j^s(X)&=\tr(X)(I+sP_j)/d,\\
 \mathcal C_{j\ell}^s(X)&=\tr(X)I/d+s\tr(P_\ell X)P_j/d,
 &&s=\pm1.
 \end{aligned}
\]
The last channel measures $P_\ell$ and prepares
$(I+s vP_j)/d$ after outcome $v$. The positive mixture
\begin{equation}\label{eq:affine-channel}
 \Phi=(1-a_0-a_1)\mathcal D_0
       +\sum_j|b_j|\mathcal P_j^{\operatorname{sign}b_j}
       +\sum_{j,\ell}|\mathsf M_{j\ell}|
              \mathcal C_{j\ell}^{\operatorname{sign}\mathsf M_{j\ell}}
\end{equation}
is therefore CPTP and has coordinates $b+\mathsf M r$. Zero terms are omitted.
Preparations vanish on trace-zero differences, while every
$\mathcal C_{j\ell}^s$ contracts their trace norm by at most one.

For the classical construction write $s,j$ as $\log_2N$-bit strings and set
$t_{s,j}=(-1)^{s\cdot j}$, omitting $j=0$. These rows form a matrix
of signs with orthogonal columns, usually called a Walsh matrix. Thus
$\sum_s t_s=0$ and $\sum_s t_st_s^{\mathsf T}=NI$. Define
\begin{equation}\label{eq:affine-walsh}
 \mathsf K(s,v)=\frac{1+t_v^{\mathsf T}(b+\mathsf M t_s)}N.
\end{equation}
Its entries are at least $(1-a_0-a_1)/N$, each row sums to one, and its
expected destination feature is $b+\mathsf M t_s$. Since
$\|\mathsf M\|_{1\to1}\le a_1$, its mean features have the claimed error bound.
A reference feature $r(x)$ is prepared with probabilities
$(1+t_s^{\mathsf T}r(x))/N$ whenever $\|r(x)\|_1\le1$.
\end{proof}
\subsection{Tracking functions of the posterior}\label{sec:tools}

The devices of the upper bounds store finitely many functions of the
posterior, such as its powers. We call them \emph{features}. The next
lemma bounds the error of a device whose stored features follow an
approximately correct affine recursion, and which at the cut reads a
hidden-state distribution off them and runs the source exactly.

\begin{lemma}[Updating features and reading the future]\label{lem:feature-error}
Suppose bounded reference features $z_t$ and actual mean features
$\widehat z_t$ obey, at successive updates,
\[
 z_t=b_t+A_tz_{t-1}+e_t,\qquad
 \widehat z_t=b_t+A_t\widehat z_{t-1},\qquad
 \|A_t\|_{1\to1}\le\kappa<1,\quad \|e_t\|_1\le\tau.
\]
If both recursions extend arbitrarily far into the past with
uniformly bounded values, their difference is at most
$\tau/(1-\kappa)$. The same bound holds after an exact preparation.
Suppose a valid affine cut readout $a+L\widehat z_t=\widehat p_t$
starts the exact source generator on the same register. If
$\|L\|_{1\to1}\le B$, $\widehat p_{t,i}\ge\mu>0$, and
\[
 \|p_t^*-(a+Lz_t)\|_1\le\epsilon,\qquad P_{p_t^*}=P_{p_{H_t}},
\]
where $p_t^*$ is a hidden probability row, then
\begin{equation}\label{eq:feature-future-bound}
 \KL(P_{p_{H_t}}\Vert P_{\widehat p_t})
 \le\frac1\mu\left(\epsilon+\frac{B\tau}{1-\kappa}\right)^2.
\end{equation}
The lower margin is required on reached mean readouts, not on every
physical input. The readout itself must be positive and normalized on
every input.
\end{lemma}
\begin{proof}
After $k$ updates the feature error is at most
$\kappa^k E_0+\tau\sum_{j=0}^{k-1}\kappa^j$.
Bounded remote-past starts give the claim as $k\to\infty$; an exact
preparation has $E_0=0$. The readout error is at most
$\epsilon+B\tau/(1-\kappa)$ in $\ell^1$. Lemma~\ref{lem:hidden-kl}
and $\sum_i v_i^2\le\|v\|_1^2$ prove
\eqref{eq:feature-future-bound} for the entire future.
\end{proof}

Lemma~\ref{lem:affine-physical} implements the affine part when its
coefficient mass is small. For power-of-two register sizes, $M$ features
fit $N$ classical states when $M\le N-1$, or quantum dimension $d$
when $M\le d^2-1$.
Unused states or dimensions are filled with any valid stochastic or
CPTP rule. If the device is a mixture of several components whose
priors have the same true future law, the lemma is applied to each
component and convexity of the divergence gives the bound for the
mixture. The bound does not grow with the length of the future.
\fi

\clearpage
\phantomsection
\label{sup:start}
\pdfbookmark[1]{Boundary examples for classical and quantum memory}{supstart}
\begin{center}\Large\bfseries Boundary examples for classical and quantum memory\end{center}
\setcounter{section}{0}
\renewcommand{\thesection}{S\arabic{section}}
\renewcommand{\theHsection}{supplement.\arabic{section}}
\setcounter{equation}{0}
\renewcommand{\theequation}{S\arabic{equation}}
\renewcommand{\theHequation}{sup.\arabic{equation}}

\noindent
These notes accompany \emph{Classical and Quantum Memory for
Conditional Future Generation}. They give two examples at the
boundary of its matching rate theorems. We use the same memory
model, error criterion and notation as the main paper. References link to the results above.
\renewcommand{\thesection}{S\arabic{section}}
\section{A source whose posterior set is a curve}
\label{app:curve-three}

The source below has three hidden states, rank three and invertible
symbol matrices, but its posteriors lie on a curve. Its error is
bounded above by $Ce^{-c r_D}$. No matching lower bound is asserted.
The faster upper bound shows why the interior hypothesis in
Theorem~\ref{thm:open-class} matters.

\begin{proposition}\label{prop:curve-three}
There is a strictly positive two-symbol source with three hidden
states, invertible symbol matrices and word-probability rank three
such that, for
all $D\ge3$,
\[
 \Gc_D\le Ce^{-cD},\qquad \Gq_D\le Ce^{-cD^2}
\]
for fixed $C,c>0$. No matching lower rate is asserted for this source.
\end{proposition}

\begin{proof}
For $M=\left(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\right)$ set
\[
 S(M)=\begin{pmatrix}a^2&2ab&b^2\\ac&ad+bc&bd\\c^2&2cd&d^2\end{pmatrix}.
\]
Then $v(p)=(p_1^2,2p_1p_2,p_2^2)$ satisfies
$v(p)S(M)=v(pM)$ and $S(MN)=S(M)S(N)$. Take
\[
 M_+=\begin{pmatrix}2&1\\1&1\end{pmatrix},\quad
 M_-=\begin{pmatrix}1&1\\1&2\end{pmatrix},\quad
 \mathsf N=S(M_+)+S(M_-)=\begin{pmatrix}5&6&2\\3&6&3\\2&6&5\end{pmatrix}.
\]
Put $\Lambda=(13+\sqrt{145})/2$, $b_\star=(\sqrt{145}-1)/12\in(9/10,1)$,
$h=(1,b_\star,1)^{\mathsf T}$ and $H=\operatorname{diag}(h)$. Since
$\mathsf Nh=\Lambda h$, the positive matrices
\[
 T_\pm=\Lambda^{-1}H^{-1}S(M_\pm)H
\]
sum to a stochastic matrix. They have determinant $\Lambda^{-3}>0$;
write $\pi$ for the positive stationary hidden law.

For $p_x=((1+x)/2,(1-x)/2)$ the invariant curve is
\[
 q(x)=\frac{v(p_x)H}{v(p_x)h}
 =\frac{((1+x)^2/2,\ b_\star(1-x^2),\ (1-x)^2/2)}{Z(x)},\qquad
 Z(x)=1+b_\star+(1-b_\star)x^2.
\]
Its source updates are $q(x)\mapsto q(f_\pm(x))$, where
$f_+(x)=(x+1)/(5+x)$ and $f_-(x)=(x-1)/(5-x)$.
The maps take $[-1,1]$ into $[-1/3,1/3]$ and contract there.
Normalized rows of long $M$ products therefore coalesce uniformly;
their pair squares and mixed products approach the same curve point.
So do positive mixtures after $H$ multiplication and normalization.
Finite-past filters thus approach $q(f_w(0))$; contraction and martingale
convergence identify the full-past posterior $q(x_H)$, with
$x_{H\pm}=f_\pm(x_H)$.
The invariant interval $I=[-1/4,1/4]$ contains this filter, and
$q_i(x)\ge1/8$ there since $Z\le2$ and the smallest numerator is $9/32$.

Constant runs, also followed by $+$, put both fixed points and $f_+$
of the negative fixed point in the posterior support. Their curve rows
span $\mathbb R^3$, as do the effects for the empty word, $+$ and $++$:
\[
 \det[h,S(M_+)h,S(M_+)^2h]=3b_\star(4b_\star^2-5)\ne0.
\]
The closed span of finite-past rows contains these limits, so the
word-probability rank is three.

We now track powers of the curve parameter. Take the features
$r_j(y)=y^j$, $1\le j\le K$, and write
$f_\sigma(z)^j=\sum_{l\ge0}a^\sigma_{jl}z^l$ for $\sigma=\pm$. The
expansion
\[
 f_\sigma(z)=\frac\sigma5+
       \sum_{l\ge1}\frac{4(-\sigma)^{l-1}}{5^{l+1}}z^l
\]
has absolute coefficient sum $2/5$, with constant term of size $1/5$.
Convolution gives $\sum_l|a_{jl}^\sigma|\le(2/5)^j$. For the affine
update with constants $a_{j0}^\sigma$ and matrix
$\mathsf M_{jl}=a_{jl}^\sigma$, $1\le j,l\le K$, the absolute sums
$U$ of the constants and $S$ of the matrix satisfy
\[
 U\le\sum_{j\ge1}5^{-j}=\frac14,\qquad
 S\le\sum_{j\ge1}\bigl[(2/5)^j-(1/5)^j\bigr]=\frac5{12},
 \qquad U+S\le\frac23.
\]
For $|y|\le1/4$ the omitted terms satisfy
\[
 \sum_{j=1}^K\Bigl|\sum_{l>K}a_{jl}^\sigma y^l\Bigr|
 \le4^{-K-1}\sum_{j\ge1}(2/5)^j=\frac16\,4^{-K},
\]
and $\sum_j|y|^j\le1/3$.
For power-of-two $N,d$, Lemma~\ref{lem:affine-physical} implements
these updates for $K=N-1$ or $K=d^2-1$ features.
The mass bounds $U+S\le2/3$, $S\le5/12$ and residual
$\tau\le(1/6)4^{-K}$ give stationary devices by
Lemma~\ref{lem:stationary-memory} (classical refresh weight $1/3$),
and feature error $E\le(2/7)4^{-K}$ by Lemma~\ref{lem:feature-error}.
Store a length-four lag word $w$: apply the oldest buffered symbol's
map, discard it and append the new symbol. Then $y=x_{t-4}$ and
$x_H=f_w(y)$, using $16N$ or $16d$ dimensions. Dephasing the quantum
word labels before the controlled local update makes it CPTP on all
inputs; the remote-past construction remains causal.

To obtain a valid cut on all inputs, set $\rho=5/4$. On $|z|\le\rho$,
\[
 |f_\pm(z)|\le3/5,\qquad |f_\pm(z)-f_\pm(0)|\le4/15.
\]
The $3/5$ disc is invariant and $|f_\pm'(z)|\le L_0:=25/121$ there.
On the same disc $|Z(z)|>9/5$ and $|q_i'(z)|\le2$: one may use
$|Z'|\le3/25$, numerator derivatives at most $8/5$, and numerator
moduli at most $34/25$. Thus for every length-four word,
\[
 |q_i(f_w(z))-q_i(f_w(0))|\le\epsilon_4:=\frac8{15}L_0^3,
 \qquad |z|\le\rho.
\]
Writing $q_i(f_w(z))=a_{iw0}+\sum_{j\ge1}a_{iwj}z^j$, Cauchy's
estimate gives $|a_{iwj}|\le\epsilon_4\rho^{-j}$ and
\[
 \sum_{j\ge1}|a_{iwj}|\le4\epsilon_4
   =\frac{32}{15}\left(\frac{25}{121}\right)^3<\frac1{32}.
\]
Also $a_{iw0}\ge1/8$. The effects
$E_{iw}=a_{iw0}I+\sum_{j=1}^Ka_{iwj}P_j$ are at least $3I/32$
and sum to $I$, since $\sum_iq_i=1$ makes all nonconstant coefficient
sums vanish. Walsh probabilities have the same margin;
direct sums over word labels define the fixed cut.

The readout coefficients satisfy
$B\le3\epsilon_4\rho^{-1}$ and the truncation residual is at most
$3\epsilon_4\sum_{j>K}5^{-j}$ in $\ell^1$. Together with the feature
error above these give
$|\widehat q_{H,i}-q_i(x_H)|\le2\,4^{-K}$ and
$\widehat q_{H,i}\ge3/32$.
The fixed cut prepares three existing labels or orthogonal vectors and
runs the exact source, as in Theorem~\ref{thm:universal-upper}, giving
$Q_H=P_{\widehat q_H}$. Lemma~\ref{lem:hidden-kl} gives the sharper
coordinatewise form of \eqref{eq:feature-future-bound}:
\[
 \KL(P_{q(x_H)}\Vert P_{\widehat q_H})
 \le\sum_{i=1}^3\frac{(q_i(x_H)-\widehat q_{H,i})^2}{\widehat q_{H,i}}
 \le128\,16^{-K}.
\]
For $D\ge64$, take the largest power
of two $N$ or $d$ at most $D/16$, so both exceed $D/32$ and are at least
four. The resulting sufficient bounds are
\[
 \Gc_D\le2048e^{-(\log16)D/32},\qquad
 \Gq_D\le2048e^{-(\log16)D^2/1024}.
\]
Padding as in Section~\ref{sec:tools} fits every $D$. For $3\le D<64$,
a device that ignores its input, starts from $\pi$ and runs the exact
three-state source
has risk at most $\max_i\log(1/\pi_i)$. Enlarging the prefactor proves
the claimed bounds for all $D\ge3$.
\end{proof}
\section{A singular source with a faster optimal rate}
\label{app:singular-boundary}

Invertibility is a substantive restriction in the two-state
classification. The following positive source has two singular
symbol matrices and a different optimal rate. The construction uses
the same feature updates and the converse uses the same forecast-rank
principle as the main results.

\begin{proposition}\label{prop:singular-boundary}
In hidden-state order $(+,-)$, let $S_{\rm fix}$ have symbol matrices
\begin{equation}\label{eq:boundary-source}
\begin{aligned}
 T_{A_+}&=\frac1{16}\begin{pmatrix}3&2\\1&2\end{pmatrix},&
 T_{A_-}&=\frac1{16}\begin{pmatrix}2&1\\2&3\end{pmatrix},\\
 T_{B_+}&=\frac1{16}\begin{pmatrix}3&1\\3&1\end{pmatrix},&
 T_{B_-}&=\frac1{16}\begin{pmatrix}1&3\\1&3\end{pmatrix}.
\end{aligned}
\end{equation}
There are constants $c,C>0$ such that, for every $D\ge2$,
\begin{equation}\label{eq:boundary-rates}
 e^{-Cr_D\log(r_D+1)}\le G_D^\diamond(S_{\rm fix})
 \le C e^{-cr_D\log(r_D+1)},
 \qquad \diamond\in\{\mathrm{cl},\mathrm q\}.
\end{equation}
Consequently, with $L_\varepsilon=\log(1/\varepsilon)$,
\[
 \Mc(\varepsilon;S_{\rm fix})
   =\Theta\!\left(\frac{L_\varepsilon}{\log L_\varepsilon}\right),
 \qquad
 \Mq(\varepsilon;S_{\rm fix})
   =\Theta\!\left(\sqrt{\frac{L_\varepsilon}{\log L_\varepsilon}}\right).
\]
\end{proposition}

\begin{proof}
The matrices are strictly positive and sum to
$\frac1{16}\left(\begin{smallmatrix}9&7\\7&9\end{smallmatrix}\right)$,
whose stationary hidden row is uniform. For posterior contrast $x$,
direct multiplication gives
\begin{equation}\label{eq:boundary-filter}
 \Pr(B_\tau\mid x)=\tfrac14,\quad x\mapsto\tau/2,
 \qquad
 \Pr(A_\sigma\mid x)=\frac{4+\sigma x}{16},\quad
 x\mapsto F_\sigma(x):=\frac{x}{4+\sigma x},
 \qquad \sigma,\tau\in\{\pm1\}.
\end{equation}
For contrast $x$, write $\pi_x=((1+x)/2,(1-x)/2)$ and
$P_x=P_{\pi_x}$. Thus $|x_H|\le1/2$ almost surely. Indeed, the probability of no
$B$ symbol in the last $k$ observations is $2^{-k}$, so a most recent
reset exists almost surely and fixes the posterior at $\pm1/2$.
The two reset contrasts give different next-$A_+$ probabilities, so
the output is not iid and its word-probability rank is two.

\emph{Moment updates.}
For $K\ge1$ put $h_1=1$, $h_j=1/2$ for $j\ge2$, and retain
$r_j(x)=h_jx^j$, $1\le j\le K$. Their reference vectors have
$\ell^1$ norm at most $3/4$ on $[-1/2,1/2]$. The power series of
$r_j(F_\sigma(x))$ has truncated update matrix
\begin{equation}\label{eq:boundary-moment-matrix}
 A_\sigma(j,\ell)=\frac{h_j}{h_\ell}(-\sigma)^{\ell-j}
       \binom{\ell-1}{j-1}4^{-\ell}\quad(\ell\ge j),
 \qquad A_\sigma(j,\ell)=0\quad(\ell<j).
\end{equation}
Its absolute column sum is $1/4$ for $\ell=1$ and
$(2^{\ell-1}+1)4^{-\ell}$ for $\ell\ge2$. Hence
$\sum_{j,\ell}|A_\sigma(j,\ell)|<7/12$.
Lemma~\ref{lem:affine-physical} implements these updates as
stochastic maps on $N$ states with $K=N-1$, or as globally CPTP
maps in dimension $d$ with $K=d^2-1$, for powers of two $N,d\ge2$.
The reference preparations are valid by the same lemma.

\emph{An exact initial part and the complete memory cost.}
Choose $J\in\mathbb N_0$. Use one extra label $(\tau,w)$ for each
$\tau\in\{\pm1\}$ and continuation word $w$ with $0\le|w|<J$.
It represents the exact contrast $x_{\tau,w}=F_w(\tau/2)$.
There are
\[
 H_J=2(2^J-1)
\]
such labels. A reset prepares $(\tau,\varnothing)$, continuations
move to its children, and the $J$th continuation prepares the moment
block exactly at the resulting contrast. For $J=0$ a reset directly
prepares the block at $\tau/2$. Subsequent continuations use
\eqref{eq:boundary-moment-matrix}. The total memory is
$H_J+N$ classical states or quantum dimension $H_J+d$.
Quantumly this is a direct sum of orthogonal initial labels and the
$d$-dimensional block. Dephase between these components, move or
prepare each initial component with its input weight, and apply its
CPTP update to the block component. These operations are CPTP on
every input, and the current label and observed symbol determine
every update.

Since $|F_\sigma(x)|\le(2/7)|x|$ on $[-1/2,1/2]$, put
$a=(2/7)^J$. Every true contrast while the memory is in the block
has magnitude at most $a/2$. The omitted power-series terms satisfy
\begin{align*}
 \tau_K
 &\le\sum_{\ell>K}\sum_{j=1}^K
       h_j\binom{\ell-1}{j-1}(a/8)^\ell\\
 &\le\frac12\sum_{\ell>K}(a/4)^\ell
 \le\frac16 a^{K+1}4^{-K}.
\end{align*}
Block entry is exact. Lemma~\ref{lem:feature-error} with contraction
$7/12$ therefore bounds the first-feature error by
\begin{equation}\label{eq:boundary-contrast-error}
 |c_H-x_H|\le\frac25 a^{K+1}4^{-K}.
\end{equation}
Here $c_H$ is the actual first mean feature in the block and the
exact contrast on an initial label. Moreover $|c_H|\le1/2$:
preparations have this property, and the first absolute row sum of
$A_\sigma$ is at most $5/12$, whereas every physical feature has
absolute value at most one.

These are stationary causal devices. At each integer time start at
the most recent observed reset, prepare its prescribed memory, and
apply the finitely many subsequent continuation updates. Classically
use fresh coins independent of the entire source; quantumly compose
the specified channels. The classical state is a function of the
observed past and these coins; the quantum density is a function of
the observed past alone. Both constructions commute with time shifts
and obey the fixed online rules. This constructs the stationary
memory rather than supplying the source posterior to the device.
The reset age is not an additional stored variable: before block
entry it is in the initial label, and after entry the same update is
used at every continuation.

\emph{Generation on the same register.}
Choose existing block vectors $g_\pm$ with $P_1g_\pm=\pm g_\pm$ and
define on the full quantum register
\[
 O=\sum_{\tau,w}x_{\tau,w}|\tau,w\rangle\langle\tau,w|
       \ \oplus\ P_1.
\]
Its norm is at most one. The instrument
\begin{equation}\label{eq:boundary-generator}
 \mathcal G_b(X)=\sum_{i,j\in\{\pm1\}}T_b(i,j)
       \tr\!\left(\frac{I+iO}{2}X\right)
       |g_j\rangle\langle g_j|
\end{equation}
is CP and sums to a trace-preserving map. On input with mean
$c=\tr(OX)$ it emits the exact source from hidden probabilities
$(1\pm c)/2$, and stores each destination hidden state in $g_j$.
Classically assign each initial label its exact contrast and each
block label its first Walsh sign; use the analogous stochastic
instrument and two existing opposite-sign block labels for the
destinations. Both generators therefore have $Q_H=P_{c_H}$ without
adding persistent memory. Lemma~\ref{lem:hidden-kl} gives
$\KL(P_x\Vert P_c)\le(x-c)^2/(1-c^2)\le(4/3)(x-c)^2$
on the reached interval. With \eqref{eq:boundary-contrast-error}, this gives
\begin{equation}\label{eq:boundary-upper-budget}
 \mathcal R\le C_0 a^{2K+2}16^{-K}
\end{equation}
for an absolute constant $C_0$.

For $D\ge16$, let $D_0$ be the largest power of two at most $D$ and
choose $J=\log_2D_0-2$, with $N=D_0/2$ or $d=D_0/2$. Then
$H_J=D_0/2-2$, so the full memory costs $D_0-2\le D$,
the block size exceeds $D/4$, and $J\ge(\log_2D)/4$.
Thus $K+1\ge r_D/16$ in both cases. The factor
$a^{2K+2}$ in \eqref{eq:boundary-upper-budget} gives the upper
bound in \eqref{eq:boundary-rates}, since
$\log(r_D+1)=O(\log D)$. Padding fits the remaining dimensions.
For the finitely many budgets $2\le D<16$, ignoring the observations
and running the exact source from its uniform hidden prior uses two
states or dimensions and has risk at most $\log2$. Increasing the
prefactor covers these budgets.

\emph{A converse at one cut.}
Put $r=r_D$, $M=r+2$, $k=\lceil\log_2M\rceil$ and $\xi=4^{-k}$.
Choose $M$ distinct sign words $u_i$ and $M$ distinct sign words
$v_j$, all of length $k$. Write
$s_w=\sum_{\ell=1}^k\sigma_\ell4^{-\ell}$ for a sign word $w$.
Fix almost any full past $H_0$ before the observed word
$B_+A_{u_i}A_{v_j}$. The reset and
$1/F_\sigma(x)=4/x+\sigma$ give a true cut contrast
\[
 X_{ij}=\frac{\xi^2}{2+s_{u_i}+\xi s_{v_j}}.
\]
This does not depend on $H_0$. The probability of each tested word
conditional on $H_0$ is
\[
 \Pr(B_+A_{u_i}A_{v_j}\mid H_0)
 =\frac{\xi^2}{4}
       \left(1+\frac{s_{u_i}+\xi s_{v_j}}2\right)
 \ge\frac5{24}\xi^2.
\]
Apply Lemma~\ref{lem:forecast-rank} with row words $B_+A_{u_i}$,
column words $A_{v_j}$, and generated word $A_+$. Its true table is
$\mathsf P=\tfrac14\mathbf1\mathbf1^{\mathsf T}+X/16$, and the
device table $\mathsf Q$ has rank at most $r$. Consequently
$\widetilde Y=16\mathsf Q-4\mathbf1\mathbf1^{\mathsf T}$ has rank
at most $r+1=M-1$. The distance of $X$ from such matrices is at
least $\sigma_{\min}(X)$. The same lemma, followed by averaging its
scalar bound over $H_0$, yields
\begin{equation}\label{eq:boundary-lower-sigma}
 \mathcal R\ge c_0\xi^2\sigma_{\min}(X)^2
\end{equation}
for an absolute $c_0>0$. In particular this argument does not require
invertibility of the reset matrices.

For completeness, write $X=\xi^2\mathsf C$ with
$\mathsf C_{ij}=1/(a_i+b_j)$, $a_i=2+s_{u_i}$ and
$b_j=\xi s_{v_j}$. Distinct sign words have $s$-values separated
by at least $4^{-k}=\xi$: the first differing sign dominates the
remaining tail. Hence the $a_i$ have gaps at least $\xi$ and the
$b_j$ have gaps at least $\xi^2$. All sums $a_i+b_j$ lie in
$(5/3,7/3)$. The Cauchy inverse identity, also obtained by taking
ratios of minors and the determinant in Lemma~\ref{lem:line-nodes},
gives
\[
 |(\mathsf C^{-1})_{ji}|
 =\frac{\prod_l|a_i+b_l|\prod_{l\ne i}|a_l+b_j|}
        {\prod_{l\ne i}|a_i-a_l|\prod_{l\ne j}|b_j-b_l|}
 \le3^{2M-1}\xi^{-3(M-1)}.
\]
It follows that
\[
 \sigma_{\min}(X)
 \ge\frac{\xi^{3M-1}}{M3^{2M-1}}
 \ge e^{-C_1M\log M},
\]
because $k=O(\log M)$. Substitution into
\eqref{eq:boundary-lower-sigma}, with $M=r+2$, proves the lower
bound in \eqref{eq:boundary-rates}. Finally, inverting
$r\log(r+1)\asymp L_\varepsilon$ gives the stated memory orders.
\end{proof}

\begingroup\small
\begin{thebibliography}{99}
\setlength{\itemsep}{2pt}
\raggedright

\bibitem{MonrasWinter}
A. Monr\`as and A. Winter,
Quantum learning of classical stochastic processes:
The Completely-Positive Realization Problem,
\emph{Journal of Mathematical Physics} \textbf{57}, 015219 (2016).
\href{https://doi.org/10.1063/1.4936935}{doi:10.1063/1.4936935}.

\bibitem{FanizzaLumbrerasWinter}
M. Fanizza, J. Lumbreras and A. Winter,
Quantum Theory in Finite Dimension Cannot Explain Every General
Process with Finite Memory,
\emph{Communications in Mathematical Physics} \textbf{405}, 50 (2024).
\href{https://doi.org/10.1007/s00220-023-04913-4}{doi:10.1007/s00220-023-04913-4}.

\bibitem{WolfPerezGarcia}
M. M. Wolf and D. P\'erez-Garc\'ia,
Assessing Quantum Dimensionality from Observable Dynamics,
\emph{Physical Review Letters} \textbf{102}, 190504 (2009).
\href{https://doi.org/10.1103/PhysRevLett.102.190504}{doi:10.1103/PhysRevLett.102.190504}.

\bibitem{FengMeng}
P. Feng and C. Meng,
Recursive memory for prediction and generation,
preprint (2026),
\href{https://arxiv.org/abs/2611.13760v1}{arXiv:2611.13760v1}.

\bibitem{Garner2017}
A. J. P. Garner, Q. Liu, J. Thompson, V. Vedral and M. Gu,
Provably unbounded memory advantage in stochastic simulation using
quantum mechanics, \emph{New Journal of Physics} \textbf{19}, 103009 (2017).
\href{https://doi.org/10.1088/1367-2630/aa82df}{doi:10.1088/1367-2630/aa82df}.

\bibitem{Ghafari2019}
F. Ghafari, N. Tischler, J. Thompson, M. Gu, L. K. Shalm,
V. B. Verma, S. W. Nam, R. B. Patel, H. M. Wiseman and G. J. Pryde,
Dimensional Quantum Memory Advantage in the Simulation of Stochastic
Processes, \emph{Physical Review X} \textbf{9}, 041013 (2019).
\href{https://doi.org/10.1103/PhysRevX.9.041013}{doi:10.1103/PhysRevX.9.041013}.

\bibitem{Elliott2020}
T. J. Elliott, C. Yang, F. C. Binder, A. J. P. Garner, J. Thompson and M. Gu,
Extreme Dimensionality Reduction with Quantum Modeling,
\emph{Physical Review Letters} \textbf{125}, 260501 (2020).
\href{https://doi.org/10.1103/PhysRevLett.125.260501}{doi:10.1103/PhysRevLett.125.260501}.

\bibitem{Yang2023}
C. Yang, A. J. P. Garner, F. Liu, N. Tischler, J. Thompson,
M.-H. Yung, M. Gu and O. Dahlsten,
Provably superior accuracy in quantum stochastic modeling,
\emph{Physical Review A} \textbf{108}, 022411 (2023).
\href{https://doi.org/10.1103/PhysRevA.108.022411}{doi:10.1103/PhysRevA.108.022411}.

\bibitem{Banchi}
L. Banchi, Accuracy vs Memory Advantage in the Quantum Simulation
of Stochastic Processes,
\emph{Machine Learning: Science and Technology} \textbf{5}, 025036 (2024).
\href{https://doi.org/10.1088/2632-2153/ad444a}{doi:10.1088/2632-2153/ad444a}.

\bibitem{SundarHMM}
R. Sundar and T. J. Elliott,
Quantum dimension reduction of hidden Markov models,
\emph{Physical Review A} \textbf{113}, 062461 (2026).
\href{https://doi.org/10.1103/plt9-cm1x}{doi:10.1103/plt9-cm1x}.

\bibitem{Thompson2017}
J. Thompson, A. J. P. Garner, V. Vedral and M. Gu,
Using quantum theory to simplify input--output processes,
\emph{npj Quantum Information} \textbf{3}, 6 (2017).
\href{https://doi.org/10.1038/s41534-016-0001-3}{doi:10.1038/s41534-016-0001-3}.

\bibitem{ChenInference}
J. Chen, A. Gupta, C. Yang, A. Neufeld, J. Thompson,
T. J. Elliott and M. Gu,
Quantum-Enhanced Inference of Conditional Future Probabilities with
Reduced Memory Cost, preprint (2026),
\href{https://arxiv.org/abs/2610.10756v1}{arXiv:2610.10756v1}.

\bibitem{Palsson}
M. S. Palsson, M. Gu, J. Ho, H. M. Wiseman and G. J. Pryde,
Experimentally modeling stochastic processes with less memory by the
use of a quantum processor, \emph{Science Advances} \textbf{3}, e1601302 (2017).
\href{https://doi.org/10.1126/sciadv.1601302}{doi:10.1126/sciadv.1601302}.

\bibitem{Binder}
F. C. Binder, J. Thompson and M. Gu,
A Practical, Unitary Simulator for Non-Markovian Complex Processes,
\emph{Physical Review Letters} \textbf{120}, 240502 (2018).
\href{https://doi.org/10.1103/PhysRevLett.120.240502}{doi:10.1103/PhysRevLett.120.240502}.

\bibitem{GaoReversal}
Z. Gao, Time Reversal and the Memory Cost of Prediction,
\href{https://hexagonmath.org/2611.00969v1}{Hexagon 2611.00969v1} (2026).

\bibitem{GaoFirst}
Z. Gao, Classical and Quantum Memory for Conditional Future Generation,
\href{https://hexagonmath.org/2611.01320v1}{Hexagon 2611.01320v1} (2026).

\bibitem{Zonnios}
M. Zonnios, A. Boyd and F. C. Binder,
Quantum generation of stochastic processes: spectral invariants and memory bounds,
\href{https://doi.org/10.1088/1367-2630/addc10}{New Journal of Physics},
\href{https://arxiv.org/abs/2412.12812}{arXiv:2412.12812}.

\bibitem{Riechers}
P. M. Riechers and T. J. Elliott,
Identifiability and minimality bounds of quantum and post-quantum models
of classical stochastic processes,
\href{https://arxiv.org/abs/2509.03004}{arXiv:2509.03004}.

\bibitem{Slim}
J. Slim, Memory Separations from a Collective-Spin Quantum Register,
\href{https://arxiv.org/abs/2610.08038}{arXiv:2610.08038} (2026).

\bibitem{Choi}
M.-D. Choi, Completely positive linear maps on complex matrices,
\emph{Linear Algebra and its Applications} \textbf{10}, 285--290 (1975).
\href{https://doi.org/10.1016/0024-3795(75)90075-0}{doi:10.1016/0024-3795(75)90075-0}.

\bibitem{Blackwell}
D. Blackwell and L. Dubins, Merging of opinions with increasing information,
\emph{Annals of Mathematical Statistics} \textbf{33}, 882--886 (1962).
\href{https://doi.org/10.1214/aoms/1177704456}{doi:10.1214/aoms/1177704456}.

\bibitem{Echoes}
R. Sundar, J. Reaper, B. Cluskey and T. J. Elliott,
Echoes of the Past: Two Modes of Collapse in Quantum Statistical Complexity,
\href{https://arxiv.org/abs/2612.28487}{arXiv:2612.28487} (2026).

\bibitem{Sectors}
T. Benoist, L. Greggio and C. Pellegrini,
Exponentially fast selection of sectors for quantum trajectories beyond
non demolition measurements,
\href{https://arxiv.org/abs/2407.18864}{arXiv:2407.18864}.

\iflongversion
\bibitem{Macdonald}
I.~G. Macdonald,
\emph{Symmetric Functions and Hall Polynomials}, 2nd ed.,
Oxford University Press, 1995.

\bibitem{SuppMat}
\hyperref[sup:start]{Boundary examples for classical and quantum memory},
supporting notes to this article.
\fi

\end{thebibliography}
\endgroup
\end{document}